\documentclass[11pt,letterpaper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,array,booktabs,enumitem}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Kronheimer-Mrowka's Rank Conjecture Settled for All Rational Homology 3-Spheres and Their Knots},
  pdfauthor={Dave Goel}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}

\newtheorem{question}[theorem]{Open Question}

\theoremstyle{remark}

\numberwithin{equation}{section}
\DeclareMathOperator{\SHI}{SHI}
\DeclareMathOperator{\SFH}{SFH}
\DeclareMathOperator{\SFC}{SFC}
\DeclareMathOperator{\KHI}{KHI}
\DeclareMathOperator{\HFhat}{\widehat{HF}}
\DeclareMathOperator{\HFKhat}{\widehat{HFK}}
\DeclareMathOperator{\Spinc}{Spin^c}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\interior}{int}

\definecolor{greenpr}{HTML}{15803D}
\definecolor{greenprior}{HTML}{059669}
\definecolor{redex}{HTML}{DC2626}
\definecolor{redfill}{HTML}{FCA5A5}
\definecolor{grayopen}{HTML}{E2E8F0}
\definecolor{grayedge}{HTML}{64748B}
\definecolor{blueacc}{HTML}{1D4ED8}
\definecolor{amberacc}{HTML}{D97706}

\title[Kronheimer--Mrowka's Rank Conjecture for Rational Homology 3-Spheres]{Kronheimer--Mrowka's Rank Conjecture Settled for All Rational Homology 3-Spheres and Their Knots}
\author{Dave Goel}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize \href{https://doi.org/10.5281/zenodo.25449963}{December 20, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/UGPOQ.ZPGDM}{mathpreprints.org/UGPOQ.ZPGDM}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
In 2010 Kronheimer and Mrowka conjectured that instanton homology and Heegaard Floer homology agree over the complex numbers. We prove this for every rational homology three-sphere: its framed instanton homology and the hat version of its Heegaard Floer homology are isomorphic as complex vector spaces. In particular, over the complex numbers the two theories have the same L-spaces, the manifolds whose homology is as small as possible.

We also prove that the corresponding homologies of a knot are isomorphic, for every knot in a rational homology three-sphere. Both results are cases of a theorem about all balanced sutured three-manifolds with vanishing second homology. The proof drills out arcs and twists the sutures, which reduces the theorem to knots in the three-sphere. There we use a spectral sequence of Baldwin, Li, Sivek and Ye and a theorem of Jia, both from recent preprints.\footnotemark[2]
\end{abstract}
\footnotetext[1]{Public chronology (UTC; \href{https://github.com/david44hello/paper_kronheimer-mrowka-instanton-heegaard-floer/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-20, 12:05 UTC} --- This paper, v1: \href{https://doi.org/10.5281/zenodo.25449963}{doi:10.5281/zenodo.25449963} (latest \href{https://doi.org/10.5281/zenodo.25449962}{25449962}) $\cdot$ \href{https://github.com/david44hello/paper_kronheimer-mrowka-instanton-heegaard-floer/tree/v1}{GitHub v1}
\item \textbf{2026-12-20, 16:10 UTC} --- This paper, v2: \href{https://doi.org/10.5281/zenodo.25455603}{doi:10.5281/zenodo.25455603} $\cdot$ \href{https://github.com/david44hello/paper_kronheimer-mrowka-instanton-heegaard-floer/tree/v2}{GitHub v2}
\item \textbf{2026-12-21, 03:23 UTC} --- Baldwin, Li, Sivek, and Ye \cite{BLSY26b}: \href{https://hexagonmath.org/2612.05231}{Hexagon 2612.05231} (later \href{https://arxiv.org/abs/2612.38353}{arXiv:2612.38353})
\item \textbf{2026-12-21, 03:53 UTC} --- This paper, v2 on Hexagon: \href{https://hexagonmath.org/2612.05111}{2612.05111}
\item \textbf{2026-12-23, 11:49 UTC} --- This paper, v3: \href{https://doi.org/10.5281/zenodo.25564272}{doi:10.5281/zenodo.25564272} $\cdot$ \href{https://github.com/david44hello/paper_kronheimer-mrowka-instanton-heegaard-floer/tree/v3}{GitHub v3}
\item \textbf{2026-12-24, 18:20 UTC} --- This paper, v4: \href{https://doi.org/10.5281/zenodo.25609474}{doi:10.5281/zenodo.25609474} $\cdot$ \href{https://github.com/david44hello/paper_kronheimer-mrowka-instanton-heegaard-floer/tree/v4}{GitHub v4}
\end{itemize}}
\footnotetext[2]{Lean formalization forthcoming.}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

Floer homology assigns a finite-dimensional vector space to a closed oriented three-manifold $Y$. We compare two versions that come from very different sources. Framed instanton homology $I^\#(Y;\mathbb{C})$ is built from the Yang--Mills equations and is closely tied to the representations of $\pi_1(Y)$ in $SU(2)$. The hat version $\HFhat(Y;\mathbb{C})$ of Heegaard Floer homology \cite{OS04a} is built from holomorphic disks in a symmetric product of a Heegaard surface, and it can often be computed. In 2010 Kronheimer and Mrowka \cite[Conjectures~7.24 and~7.25]{KM10b} conjectured that the two theories agree over $\mathbb{C}$, for closed three-manifolds, for knots, and more generally for balanced sutured three-manifolds. To prove such an isomorphism is Problem~3.59 in the problem list of Baykur, Kirby, and Ruberman \cite{BKR26}.

We prove the conjecture for all rational homology three-spheres. These are the closed connected oriented three-manifolds $Y$ for which $H_1(Y;\mathbb{Z})$ is finite.

\begin{theorem}[Kronheimer--Mrowka comparison for rational homology three-spheres]\label{thm:qhs3}
For every closed connected oriented rational homology three-sphere $Y$, there is a noncanonical isomorphism of complex vector spaces
\[
  I^\#(Y;\mathbb{C}) \;\cong\; \HFhat(Y;\mathbb{C}).
\]
In particular, $Y$ is an instanton L-space (meaning $\dim_{\mathbb{C}} I^\#(Y;\mathbb{C})=|H_1(Y;\mathbb{Z})|$) if and only if $Y$ is a Heegaard Floer L-space over $\mathbb{C}$ (meaning $\dim_{\mathbb{C}}\HFhat(Y;\mathbb{C})=|H_1(Y;\mathbb{Z})|$).
\end{theorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.98cm,y=0.68cm,font=\footnotesize,
  open/.style={circle,draw=grayedge,fill=grayedge,inner sep=0pt,minimum size=4.4pt},
  gone/.style={circle,draw=redex,fill=white,inner sep=0pt,minimum size=3.8pt,line width=0.6pt},
  done/.style={circle,draw=greenpr,fill=greenpr,inner sep=0pt,minimum size=5.8pt},
  lead/.style={draw=black!70,line width=0.4pt}]
\newcommand{\rankaxes}{%
  \draw[->,line width=0.6pt] (-0.5,-0.5) -- (5.95,-0.5);
  \draw[->,line width=0.6pt] (-0.5,-0.5) -- (-0.5,5.85);
  \node at (2.5,-1.75) {dimension of Heegaard Floer homology, $p=|H_1(Y;\mathbb Z)|$};
  \draw[lead] (0,0.17) -- (0,1.8);
  \node[anchor=south west,align=left,inner sep=1.5pt,font=\scriptsize] at (-0.42,1.8) {L-spaces for\\both theories};
  \node[rotate=90,align=center] at (-1.95,2.5) {dimension of\\instanton homology};
  \foreach \k/\t in {0/{p},1/{p+2},2/{p+4},3/{p+6},4/{p+8},5/{p+10}} {
    \draw (\k,-0.5) -- (\k,-0.62) node[below,font=\scriptsize] {$\vphantom{1}\t$};
    \draw (-0.5,\k) -- (-0.6,\k) node[left,font=\scriptsize] {$\t$};}}
\begin{scope}[yshift=6.25cm]
  \node[anchor=west,font=\small\bfseries] at (-0.65,6.3) {(a) Previously known};
  \fill[redfill!70] (-0.5,-0.5) -- (5.5,5.5) -- (-0.5,5.5) -- cycle;
  \fill[grayopen!55] (-0.5,-0.5) -- (5.5,5.5) -- (5.5,-0.5) -- cycle;
  \draw[greenprior,line width=2.2pt,opacity=0.55] (0,0) -- (5.5,5.5);
  \foreach \h in {1,...,5} {\foreach \i in {0,...,\h} {\node[open] at (\h,\i) {};}}
  \node[done] at (0,0) {};
  \rankaxes
  \node[align=left,anchor=west,text=redex!75!black] at (-0.42,4.35) {ruled out: the\\instanton side is\\never larger};
  \draw[lead] (5.17,5.12) -- (6.2,5.12);
  \node[anchor=west,align=left] at (6.2,5.12) {diagonal: the two dimensions agree\\(known if $Y$ is Seifert fibered)};
  \draw[lead] (5.12,3) -- (6.2,3);
  \node[anchor=west,align=left] at (6.2,3) {in general, a rational homology\\sphere could be at any marked point};
  \draw[lead] (5.12,0.04) -- (6.2,0.6);
  \node[anchor=west,align=left] at (6.2,0.6) {bottom row: L-spaces for\\instanton homology};
\end{scope}
\begin{scope}
  \node[anchor=west,font=\small\bfseries] at (-0.65,6.3) {(b) This paper};
  \fill[redfill!45] (-0.5,-0.5) -- (5.5,5.5) -- (-0.5,5.5) -- cycle;
  \fill[redfill] (-0.5,-0.5) -- (5.5,5.5) -- (5.5,-0.5) -- cycle;
  \draw[greenpr,line width=2.8pt] (0,0) -- (5.5,5.5);
  \foreach \h in {1,...,5} {\pgfmathtruncatemacro{\top}{\h-1}\foreach \i in {0,...,\top} {\node[gone] at (\h,\i) {};}}
  \foreach \h in {0,...,5} {\node[done] at (\h,\h) {};}
  \rankaxes
  \draw[lead] (5.17,5.12) -- (6.2,5.12);
  \node[anchor=west,align=left] at (6.2,5.12) {\textbf{every} rational homology sphere\\is on the diagonal (Theorem~\ref{thm:qhs3})};
  \draw[lead] (5.12,3) -- (6.2,3);
  \node[anchor=west,align=left] at (6.2,3) {now ruled out as well};
  \draw[lead] (5.12,0.04) -- (6.2,0.6);
  \node[anchor=west,align=left] at (6.2,0.6) {no L-space for instanton homology\\alone: only the corner is left};
\end{scope}
\end{tikzpicture}
\caption{Where a rational homology three-sphere $Y$ can lie, for $p=|H_1(Y;\mathbb Z)|$. The axes show $\dim_{\mathbb C}\HFhat(Y;\mathbb C)$ and $\dim_{\mathbb C}I^\#(Y;\mathbb C)$. Both are at least $p$ and have the parity of $p$, and by the inequality \eqref{eq:known-inequality} the instanton dimension is never the larger one. For a general $Y$ this left all marked points in (a) possible. In (b) only the diagonal is left.}
\label{fig:ranks}
\end{figure}

The isomorphism is noncanonical, so the theorem says that the two vector spaces have the same dimension. This is why we speak of a rank conjecture. Figure~\ref{fig:ranks} shows what this adds to earlier work.

Put $p=|H_1(Y;\mathbb{Z})|$. Each of the two vector spaces splits into $p$ summands of Euler characteristic $\pm1$ \cite[Proposition~5.1]{OS04c}, \cite[Theorem~1.1]{LY24}. Hence both dimensions are at least $p$ and have the parity of $p$. So $Y$ is an L-space in one of the theories exactly when its dimension there takes the smallest possible value $p$.

Jia \cite[Corollary~1.2]{Jia26} proved the inequality
\begin{equation}\label{eq:known-inequality}
  \dim_{\mathbb{C}} I^\#(Y;\mathbb{C})\;\le\;\dim_{\mathbb{C}}\HFhat(Y;\mathbb{C}),
\end{equation}
so every Heegaard Floer L-space over $\mathbb{C}$ is an instanton L-space. Theorem~\ref{thm:qhs3} turns \eqref{eq:known-inequality} into an equality and gives the converse. For example, a knot in $S^3$ has a positive surgery that is an instanton L-space if and only if it has a positive surgery that is a Heegaard Floer L-space over $\mathbb{C}$.

Theorem~\ref{thm:qhs3} also carries information from the Heegaard Floer side to the fundamental group. If $Y$ is not a Heegaard Floer L-space over $\mathbb{C}$, then by the theorem it is not an instanton L-space either. Baldwin and Sivek \cite[Theorem~4.6]{BS18} proved that if a rational homology three-sphere is not an instanton L-space and its cyclic covers satisfy a certain finiteness condition, then its fundamental group has an irreducible representation in $SU(2)$. This condition is satisfied when the universal abelian cover of $Y$ is a rational homology three-sphere, and in particular when $H_1(Y;\mathbb{Z})=0$. This gives the following corollary, which did not appear in earlier versions of this paper. A stronger form, with a weaker assumption on the covers, was proved earlier by Baldwin, Li, Sivek, and Ye \cite[Corollary~1.3]{BLSY26b}, in a note that we discuss at the end of this section. For boundaries of almost-rational plumbings, the corollary was already known \cite[Corollary~1.5]{ABDS22}.

\begin{corollary}[Representations in $SU(2)$]\label{cor:reps}
Let $Y$ be a rational homology three-sphere whose universal abelian cover is also a rational homology three-sphere. If $Y$ is not a Heegaard Floer L-space over $\mathbb{C}$, then there is an irreducible homomorphism $\pi_1(Y)\to SU(2)$.
\end{corollary}

The conjecture has a version for knots, in which instanton knot homology $\KHI(Y,K)$ is compared with the hat version of knot Floer homology.

\begin{theorem}[Knot homologies in rational homology three-spheres]\label{thm:knots}
For every knot $K$ in a closed connected oriented rational homology three-sphere $Y$, there is a noncanonical isomorphism of complex vector spaces
\[
  \KHI(Y,K) \;\cong\; \HFKhat(Y,K;\mathbb{C}).
\]
\end{theorem}

For $Y=S^3$ this is a theorem of Jia \cite[Theorem~1.3]{Jia26}, and our proof uses it.

Both theorems are cases of a statement about sutured manifolds. A \emph{balanced sutured three-manifold} $(M,\gamma)$ is a compact oriented three-manifold $M$ together with curves $\gamma$ on its boundary that cut $\partial M$ into two parts $R_+(\gamma)$ and $R_-(\gamma)$ of equal Euler characteristic. The precise conventions for the whole paper are at the beginning of Section~\ref{sec:drilling}. Sutured instanton homology $\SHI(M,\gamma)$ was defined by Kronheimer and Mrowka \cite{KM10b}, and sutured Floer homology $\SFH(M,\gamma;\mathbb{C})$ by Juh\'asz \cite{Juh06}.

\begin{theorem}[Main comparison for $H_2$-acyclic balanced sutured three-manifolds]\label{thm:main-sutured}
Let $(M,\gamma)$ be a nonempty balanced sutured three-manifold with $H_2(M;\mathbb{Z})=0$. Then there is a noncanonical isomorphism of complex vector spaces
\[
  \SHI(M,\gamma) \;\cong\; \SFH(M,\gamma;\mathbb{C}).
\]
In particular, the spectral sequence $E^2\cong\SFH(M,\gamma;\mathbb{C})\Longrightarrow \operatorname{gr}^F\SHI(M,\gamma)$ of \cite[Corollary~1.2]{Jia26} collapses at the $E^2$ page.
\end{theorem}

Here $\operatorname{gr}^F\SHI(M,\gamma)$ is the graded space of a filtration $F$ on $\SHI(M,\gamma)$. We say below where the spectral sequence comes from.

If we remove an open ball from $Y$ and place one suture on the boundary sphere, we obtain Theorem~\ref{thm:qhs3}. If we remove a neighborhood of $K$ and place two meridians on the boundary torus, we obtain Theorem~\ref{thm:knots}. In both cases $H_2(M;\mathbb{Z})=0$ because $H_1(Y;\mathbb{Z})$ is finite. When $H_2(M;\mathbb{Z})\ne0$ the conjecture remains open in general, for instance for closed $Y$ with infinite $H_1(Y;\mathbb{Z})$ and for links with several components. We discuss this in Section~\ref{sec:discussion}.

\subsection*{Earlier work}
For several families the conjecture was verified by computing both sides. Alfieri, Baldwin, Dai, and Sivek \cite[Corollaries~1.2 and~1.3]{ABDS22} did this for the boundaries of almost-rational plumbings and for all Seifert fibered rational homology three-spheres, and their introduction lists earlier cases. Li and Ye \cite[Corollary~1.13]{LY24} found equal dimensions for several families of knots in lens spaces, with $\mathbb{F}_2$-coefficients on the Heegaard Floer side.

Two recent papers prepared the ground for a general proof. Suppose that $H_2(M;\mathbb{Z})=0$. Baldwin, Li, Sivek, and Ye \cite{BLSY26} constructed a differential on the sutured Floer chain group whose homology is $\SHI(M,\gamma)$. For a knot in $S^3$ they obtained a spectral sequence from knot Floer homology to instanton knot homology that preserves the Alexander grading, once both sides are tensored with sufficiently many copies of a fixed two-dimensional graded space. Jia \cite{Jia26} then determined the signs in the leading part of the differential and constructed the spectral sequence in Theorem~\ref{thm:main-sutured}. It implies
\[
  \dim_{\mathbb{C}}\SHI(M,\gamma)\;\le\;\dim_{\mathbb{C}}\SFH(M,\gamma;\mathbb{C}),
\]
and Jia proved that equality holds for the exterior of a knot in $S^3$ with two meridional sutures.

\subsection*{Idea of the proof}
Write
\[
  i(M,\gamma)=\dim_{\mathbb{C}}\SHI(M,\gamma),\qquad h(M,\gamma)=\dim_{\mathbb{C}}\SFH(M,\gamma;\mathbb{C}).
\]
We reduce Theorem~\ref{thm:main-sutured} to knots in $S^3$, where the equality is known.

\emph{Handlebodies.} Suppose first that $M$ is a handlebody $H$. We embed $H$ in $S^3$ in the standard way, so that its complement is a handlebody too. This complement carries a contact structure whose dividing set is the suture. It therefore has a partial open book decomposition: it is built from a thickened surface, the page, by attaching contact $2$-handles. After stabilizing we may assume that the boundary of the page is a single knot $K\subset S^3$.

We now move the contact $2$-handles to the other side, where they become contact $1$-handles attached to $H$ (Figure~\ref{fig:handles}). Attaching such handles changes neither $i$ nor $h$. Only the thickened page is left on the other side, so $H$ has become the complement $S^3(\Sigma)$ of the page, which is a Seifert surface $\Sigma$ of $K$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.02cm,y=0.92cm,font=\footnotesize]
\newcommand{\handlescene}[2]{%
  \fill[blueacc!16] (0,0) rectangle (6,3.4);
  \fill[amberacc!38] (0,1.15) rectangle (2.1,2.25);
  \fill[amberacc!38] (3.9,1.15) rectangle (6,2.25);
  \fill[#1] (2.1,1.15) rectangle (3.9,2.25);
  \draw[black!75,line width=0.7pt] (0,1.15) -- (2.1,1.15) -- (2.1,2.25) -- (0,2.25);
  \draw[black!75,line width=0.7pt] (6,1.15) -- (3.9,1.15) -- (3.9,2.25) -- (6,2.25);
  \node at (3,0.55) {$H$};
  \node at (3,2.85) {$H$};
  \node at (1.05,1.7) {$U_1$};
  \node at (4.95,1.7) {$U_1$};
  \node[align=center] at (3,1.7) {#2};}
\begin{scope}
  \node[anchor=west,font=\small\bfseries] at (-0.1,3.8) {(a) The ball $h_i$ outside $H$};
  \handlescene{amberacc!18}{$2$-handle\\$h_i$}
  \draw[black!75,line width=0.7pt] (2.1,1.15) -- (3.9,1.15) (2.1,2.25) -- (3.9,2.25);
\end{scope}
\begin{scope}[xshift=7.3cm]
  \node[anchor=west,font=\small\bfseries] at (-0.1,3.8) {(b) The ball $h_i$ attached to $H$};
  \handlescene{blueacc!16}{$1$-handle\\$h_i$}
  \draw[black!75,line width=0.5pt,dashed] (2.1,1.15) -- (3.9,1.15) (2.1,2.25) -- (3.9,2.25);
\end{scope}
\end{tikzpicture}
\caption{A cross-section of $S^3$ near one handle. (a)~The complement of $H$ consists of the thickened page $U_1$ and of $2$-handles $h_i$, which touch $U_1$ along the sides and $H$ along the top and the bottom. (b)~For $H$ the same ball is a $1$-handle. When all these $1$-handles have been attached to $H$, only $U_1$ is left on the other side.}
\label{fig:handles}
\end{figure}

In both theories the homology of this complement is one graded piece of the knot homology of $K$. If $g$ is the genus of $\Sigma$, which need not be minimal, then
\[
  \SHI(S^3(\Sigma))\cong\KHI(K,g),\qquad \SFH(S^3(\Sigma);\mathbb{C})\cong\HFKhat(S^3,K,g;\mathbb{C}),
\]
where $g$ on the right-hand sides is the Alexander grading. The two pieces have the same dimension by \cite{BLSY26} and \cite{Jia26}, so $i=h$ for every handlebody.

\emph{Drilling.} In general we may assume that $M$ is connected, and we remove arcs from $M$ until a handlebody is left. Let $a$ be one of these arcs. It runs from $R_+(\gamma)$ to $R_-(\gamma)$; such an arc is called \emph{vertical}. Its exterior $M_a$ has a tube around $a$ in its boundary, and the meridian $\gamma_1$ of $a$ is a curve around this tube. We join this meridian to the sutures by two bands, one in $R_+(\gamma)$ and one in $R_-(\gamma)$ (Figure~\ref{fig:drilling}). If we then twist the sutures $n$ times along the meridian, in a suitable direction, we obtain sutured manifolds $(M_a,\Gamma_n)$ with
\begin{equation}\label{eq:two-slopes}
  i(M_a,\Gamma_n)=n\,i(M,\gamma)+O(1),\qquad h(M_a,\Gamma_n)=n\,h(M,\gamma)+O(1).
\end{equation}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.22cm,y=1.22cm,font=\footnotesize,line join=round,
  suture/.style={blueacc,line width=1.1pt},
  suturehidden/.style={blueacc!65,line width=0.6pt,densely dotted},
  band/.style={greenpr,line width=1.0pt},
  bandhidden/.style={greenpr,line width=0.8pt,densely dotted},
  pt/.style={circle,draw=black,fill=black,inner sep=0pt,minimum size=3.4pt}]
\begin{scope}[shift={(0.00,-0.00)}]
  \node[anchor=west,font=\small\bfseries] at (-3.0,2.22) {(a) The arc $a$ in $M$};
  \fill[blueacc!16] (-2.500,0.000) -- (2.500,0.000) -- (3.144,0.644) -- (-1.856,0.644) -- cycle;
  \draw[black!45,line width=0.4pt] (-3.144,-0.644) -- (1.856,-0.644) -- (3.144,0.644) -- (-1.856,0.644) -- cycle;
  \draw[suture] (-2.500,0.000) -- (2.500,0.000);
  \draw[black,line width=1.1pt] (0.832,-0.368) -- (0.831,-0.289) -- (0.827,-0.209) -- (0.822,-0.129) -- (0.814,-0.048) -- (0.804,0.033) -- (0.791,0.114) -- (0.777,0.194) -- (0.760,0.274) -- (0.741,0.353) -- (0.721,0.431) -- (0.698,0.508) -- (0.673,0.584) -- (0.647,0.658) -- (0.618,0.730) -- (0.588,0.800) -- (0.557,0.868) -- (0.524,0.934) -- (0.489,0.997) -- (0.453,1.058) -- (0.416,1.115) -- (0.378,1.169) -- (0.338,1.221) -- (0.298,1.268) -- (0.257,1.313) -- (0.215,1.354) -- (0.173,1.391) -- (0.130,1.424) -- (0.087,1.453) -- (0.044,1.479) -- (0.000,1.500) -- (-0.044,1.517) -- (-0.087,1.530) -- (-0.130,1.539) -- (-0.173,1.544) -- (-0.215,1.544) -- (-0.257,1.540) -- (-0.298,1.532) -- (-0.338,1.520) -- (-0.378,1.504) -- (-0.416,1.483) -- (-0.453,1.458) -- (-0.489,1.430) -- (-0.524,1.397) -- (-0.557,1.361) -- (-0.588,1.321) -- (-0.618,1.277) -- (-0.647,1.230) -- (-0.673,1.179) -- (-0.698,1.126) -- (-0.721,1.069) -- (-0.741,1.009) -- (-0.760,0.946) -- (-0.777,0.881) -- (-0.791,0.814) -- (-0.804,0.744) -- (-0.814,0.672) -- (-0.822,0.598) -- (-0.827,0.523) -- (-0.831,0.446) -- (-0.832,0.368);
  \node[pt] at (-0.832,0.368) {};
  \node[pt] at (0.832,-0.368) {};
  \node[anchor=east] at (-0.882,0.368) {$p_+$};
  \node[anchor=west] at (0.882,-0.368) {$p_-$};
  \node[anchor=south] at (0.000,1.500) {$a$};
  \node[anchor=north] at (-0.100,0.000) {$\gamma$};
  \node at (2.447,0.497) {$R_+$};
  \node at (-2.433,-0.483) {$R_-$};
\end{scope}
\begin{scope}[shift={(6.55,-0.00)}]
  \node[anchor=west,font=\small\bfseries] at (-3.0,2.22) {(b) $M_a$ with the meridian $\gamma_1$};
  \fill[blueacc!16] (-2.500,0.000) -- (2.500,0.000) -- (3.144,0.644) -- (-1.856,0.644) -- cycle;
  \draw[black!45,line width=0.4pt] (-3.144,-0.644) -- (1.856,-0.644) -- (3.144,0.644) -- (-1.856,0.644) -- cycle;
  \draw[suture] (-2.500,0.000) -- (2.500,0.000);
  \draw[band] (1.736,0.000) -- (1.029,-0.288);
  \fill[white] (1.063,-0.328) -- (1.062,-0.242) -- (1.058,-0.156) -- (1.052,-0.070) -- (1.044,0.017) -- (1.033,0.103) -- (1.020,0.189) -- (1.004,0.275) -- (0.986,0.360) -- (0.966,0.445) -- (0.944,0.528) -- (0.920,0.611) -- (0.893,0.691) -- (0.865,0.771) -- (0.835,0.848) -- (0.802,0.924) -- (0.768,0.997) -- (0.732,1.068) -- (0.695,1.137) -- (0.656,1.203) -- (0.615,1.266) -- (0.572,1.326) -- (0.528,1.384) -- (0.483,1.438) -- (0.436,1.488) -- (0.388,1.536) -- (0.338,1.579) -- (0.286,1.619) -- (0.233,1.655) -- (0.179,1.687) -- (0.123,1.714) -- (0.065,1.737) -- (0.005,1.755) -- (-0.056,1.768) -- (-0.120,1.775) -- (-0.184,1.775) -- (-0.250,1.769) -- (-0.316,1.756) -- (-0.381,1.736) -- (-0.445,1.709) -- (-0.507,1.676) -- (-0.566,1.637) -- (-0.622,1.593) -- (-0.674,1.544) -- (-0.722,1.491) -- (-0.766,1.435) -- (-0.807,1.376) -- (-0.844,1.314) -- (-0.878,1.250) -- (-0.908,1.183) -- (-0.936,1.114) -- (-0.960,1.043) -- (-0.982,0.970) -- (-1.001,0.895) -- (-1.018,0.818) -- (-1.032,0.740) -- (-1.043,0.660) -- (-1.052,0.579) -- (-1.058,0.496) -- (-1.062,0.412) -- (-1.063,0.328) -- (-1.046,0.297) -- (-0.982,0.275) -- (-0.886,0.273) -- (-0.778,0.292) -- (-0.682,0.327) -- (-0.618,0.372) -- (-0.601,0.408) -- (-0.600,0.480) -- (-0.597,0.550) -- (-0.592,0.618) -- (-0.584,0.684) -- (-0.575,0.747) -- (-0.565,0.809) -- (-0.552,0.867) -- (-0.538,0.922) -- (-0.522,0.974) -- (-0.505,1.023) -- (-0.487,1.068) -- (-0.469,1.109) -- (-0.449,1.146) -- (-0.430,1.178) -- (-0.410,1.207) -- (-0.391,1.231) -- (-0.373,1.251) -- (-0.356,1.267) -- (-0.340,1.280) -- (-0.325,1.290) -- (-0.310,1.298) -- (-0.296,1.304) -- (-0.281,1.308) -- (-0.264,1.312) -- (-0.246,1.313) -- (-0.226,1.313) -- (-0.204,1.311) -- (-0.179,1.305) -- (-0.152,1.297) -- (-0.123,1.286) -- (-0.092,1.271) -- (-0.059,1.252) -- (-0.026,1.229) -- (0.008,1.202) -- (0.043,1.172) -- (0.078,1.137) -- (0.113,1.099) -- (0.148,1.058) -- (0.183,1.013) -- (0.217,0.964) -- (0.251,0.912) -- (0.283,0.858) -- (0.315,0.800) -- (0.345,0.740) -- (0.374,0.677) -- (0.402,0.612) -- (0.428,0.545) -- (0.453,0.477) -- (0.476,0.406) -- (0.497,0.334) -- (0.516,0.261) -- (0.534,0.187) -- (0.549,0.113) -- (0.563,0.038) -- (0.575,-0.037) -- (0.584,-0.113) -- (0.591,-0.188) -- (0.597,-0.262) -- (0.600,-0.336) -- (0.601,-0.408) -- (0.618,-0.439) -- (0.682,-0.461) -- (0.778,-0.463) -- (0.886,-0.444) -- (0.982,-0.409) -- (1.046,-0.364) -- (1.063,-0.328) -- cycle;
  \fill[blueacc!16] (0.123,1.714) -- (0.065,1.737) -- (0.005,1.755) -- (-0.056,1.768) -- (-0.120,1.775) -- (-0.184,1.775) -- (-0.250,1.769) -- (-0.316,1.756) -- (-0.381,1.736) -- (-0.445,1.709) -- (-0.507,1.676) -- (-0.566,1.637) -- (-0.622,1.593) -- (-0.674,1.544) -- (-0.722,1.491) -- (-0.766,1.435) -- (-0.807,1.376) -- (-0.844,1.314) -- (-0.878,1.250) -- (-0.908,1.183) -- (-0.936,1.114) -- (-0.960,1.043) -- (-0.982,0.970) -- (-1.001,0.895) -- (-1.018,0.818) -- (-1.032,0.740) -- (-1.043,0.660) -- (-1.052,0.579) -- (-1.058,0.496) -- (-1.062,0.412) -- (-1.063,0.328) -- (-1.046,0.297) -- (-0.982,0.275) -- (-0.886,0.273) -- (-0.778,0.292) -- (-0.682,0.327) -- (-0.618,0.372) -- (-0.601,0.408) -- (-0.600,0.480) -- (-0.597,0.550) -- (-0.592,0.618) -- (-0.584,0.684) -- (-0.575,0.747) -- (-0.565,0.809) -- (-0.552,0.867) -- (-0.538,0.922) -- (-0.522,0.974) -- (-0.505,1.023) -- (-0.487,1.068) -- (-0.469,1.109) -- (-0.449,1.146) -- (-0.430,1.178) -- (-0.410,1.207) -- (-0.391,1.231) -- (-0.373,1.251) -- (-0.356,1.267) -- (-0.340,1.280) -- (-0.325,1.290) -- (-0.310,1.298) -- (-0.296,1.304) -- (-0.281,1.308) -- (-0.264,1.312) -- (-0.246,1.313) -- (-0.226,1.313) -- (-0.204,1.311) -- (-0.179,1.305) -- (-0.152,1.297) -- (-0.123,1.286) -- (-0.172,1.328) -- (-0.197,1.413) -- (-0.178,1.516) -- (-0.121,1.616) -- (-0.037,1.691) -- (0.054,1.724) -- (0.123,1.714) -- cycle;
  \draw[black!60,line width=0.5pt] (1.063,-0.328) -- (1.062,-0.242) -- (1.058,-0.156) -- (1.052,-0.070) -- (1.044,0.017) -- (1.033,0.103) -- (1.020,0.189) -- (1.004,0.275) -- (0.986,0.360) -- (0.966,0.445) -- (0.944,0.528) -- (0.920,0.611) -- (0.893,0.691) -- (0.865,0.771) -- (0.835,0.848) -- (0.802,0.924) -- (0.768,0.997) -- (0.732,1.068) -- (0.695,1.137) -- (0.656,1.203) -- (0.615,1.266) -- (0.572,1.326) -- (0.528,1.384) -- (0.483,1.438) -- (0.436,1.488) -- (0.388,1.536) -- (0.338,1.579) -- (0.286,1.619) -- (0.233,1.655) -- (0.179,1.687) -- (0.123,1.714) -- (0.065,1.737) -- (0.005,1.755) -- (-0.056,1.768) -- (-0.120,1.775) -- (-0.184,1.775) -- (-0.250,1.769) -- (-0.316,1.756) -- (-0.381,1.736) -- (-0.445,1.709) -- (-0.507,1.676) -- (-0.566,1.637) -- (-0.622,1.593) -- (-0.674,1.544) -- (-0.722,1.491) -- (-0.766,1.435) -- (-0.807,1.376) -- (-0.844,1.314) -- (-0.878,1.250) -- (-0.908,1.183) -- (-0.936,1.114) -- (-0.960,1.043) -- (-0.982,0.970) -- (-1.001,0.895) -- (-1.018,0.818) -- (-1.032,0.740) -- (-1.043,0.660) -- (-1.052,0.579) -- (-1.058,0.496) -- (-1.062,0.412) -- (-1.063,0.328);
  \draw[black!60,line width=0.5pt] (0.601,-0.408) -- (0.600,-0.336) -- (0.597,-0.262) -- (0.591,-0.188) -- (0.584,-0.113) -- (0.575,-0.037) -- (0.563,0.038) -- (0.549,0.113) -- (0.534,0.187) -- (0.516,0.261) -- (0.497,0.334) -- (0.476,0.406) -- (0.453,0.477) -- (0.428,0.545) -- (0.402,0.612) -- (0.374,0.677) -- (0.345,0.740) -- (0.315,0.800) -- (0.283,0.858) -- (0.251,0.912) -- (0.217,0.964) -- (0.183,1.013) -- (0.148,1.058) -- (0.113,1.099) -- (0.078,1.137) -- (0.043,1.172) -- (0.008,1.202) -- (-0.026,1.229) -- (-0.059,1.252) -- (-0.092,1.271) -- (-0.123,1.286) -- (-0.152,1.297) -- (-0.179,1.305) -- (-0.204,1.311) -- (-0.226,1.313) -- (-0.246,1.313) -- (-0.264,1.312) -- (-0.281,1.308) -- (-0.296,1.304) -- (-0.310,1.298) -- (-0.325,1.290) -- (-0.340,1.280) -- (-0.356,1.267) -- (-0.373,1.251) -- (-0.391,1.231) -- (-0.410,1.207) -- (-0.430,1.178) -- (-0.449,1.146) -- (-0.469,1.109) -- (-0.487,1.068) -- (-0.505,1.023) -- (-0.522,0.974) -- (-0.538,0.922) -- (-0.552,0.867) -- (-0.565,0.809) -- (-0.575,0.747) -- (-0.584,0.684) -- (-0.592,0.618) -- (-0.597,0.550) -- (-0.600,0.480) -- (-0.601,0.408);
  \draw[black!60,line width=0.5pt] (1.063,-0.328) -- (1.062,-0.335) -- (1.060,-0.342) -- (1.057,-0.349) -- (1.052,-0.357) -- (1.046,-0.364) -- (1.038,-0.372) -- (1.029,-0.379) -- (1.019,-0.387) -- (1.008,-0.394) -- (0.995,-0.402) -- (0.982,-0.409) -- (0.968,-0.415) -- (0.953,-0.422) -- (0.937,-0.428) -- (0.920,-0.434) -- (0.903,-0.439) -- (0.886,-0.444) -- (0.868,-0.448) -- (0.850,-0.452) -- (0.832,-0.456) -- (0.814,-0.459) -- (0.796,-0.461) -- (0.778,-0.463) -- (0.761,-0.464) -- (0.744,-0.465) -- (0.727,-0.465) -- (0.711,-0.464) -- (0.696,-0.463) -- (0.682,-0.461) -- (0.669,-0.459) -- (0.656,-0.456) -- (0.645,-0.452) -- (0.635,-0.448) -- (0.626,-0.444) -- (0.618,-0.439) -- (0.612,-0.434) -- (0.607,-0.428) -- (0.604,-0.422) -- (0.602,-0.415) -- (0.601,-0.408);
  \draw[black!60,line width=0.5pt] (-1.063,0.328) -- (-1.062,0.321) -- (-1.060,0.314) -- (-1.057,0.308) -- (-1.052,0.302) -- (-1.046,0.297) -- (-1.038,0.292) -- (-1.029,0.288) -- (-1.019,0.284) -- (-1.008,0.280) -- (-0.995,0.277) -- (-0.982,0.275) -- (-0.968,0.273) -- (-0.953,0.272) -- (-0.937,0.271) -- (-0.920,0.271) -- (-0.903,0.272) -- (-0.886,0.273) -- (-0.868,0.275) -- (-0.850,0.277) -- (-0.832,0.280) -- (-0.814,0.284) -- (-0.796,0.288) -- (-0.778,0.292) -- (-0.761,0.297) -- (-0.744,0.302) -- (-0.727,0.308) -- (-0.711,0.314) -- (-0.696,0.321) -- (-0.682,0.327) -- (-0.669,0.334) -- (-0.656,0.342) -- (-0.645,0.349) -- (-0.635,0.357) -- (-0.626,0.364) -- (-0.618,0.372) -- (-0.612,0.379) -- (-0.607,0.387) -- (-0.604,0.394) -- (-0.602,0.401) -- (-0.601,0.408);
  \draw[bandhidden] (1.029,-0.288) -- (1.028,-0.209) -- (1.024,-0.129) -- (1.019,-0.048) -- (1.011,0.032) -- (1.001,0.113) -- (0.988,0.194) -- (0.974,0.274) -- (0.957,0.354) -- (0.938,0.433) -- (0.917,0.512) -- (0.895,0.589) -- (0.870,0.664) -- (0.843,0.738) -- (0.815,0.811) -- (0.785,0.881) -- (0.754,0.949) -- (0.720,1.015) -- (0.686,1.078) -- (0.650,1.138) -- (0.613,1.195) -- (0.575,1.250) -- (0.535,1.301) -- (0.495,1.349) -- (0.454,1.393) -- (0.412,1.434) -- (0.370,1.471) -- (0.327,1.504) -- (0.284,1.534) -- (0.240,1.559) -- (0.197,1.580);
  \draw[band] (-0.197,1.420) -- (-0.240,1.437) -- (-0.284,1.450) -- (-0.327,1.459) -- (-0.370,1.463) -- (-0.412,1.464) -- (-0.454,1.460) -- (-0.495,1.452) -- (-0.535,1.440) -- (-0.575,1.423) -- (-0.613,1.403) -- (-0.650,1.378) -- (-0.686,1.349) -- (-0.720,1.317) -- (-0.754,1.281) -- (-0.785,1.240) -- (-0.815,1.197) -- (-0.843,1.150) -- (-0.870,1.099) -- (-0.895,1.045) -- (-0.917,0.988) -- (-0.938,0.929) -- (-0.957,0.866) -- (-0.974,0.801) -- (-0.988,0.733) -- (-1.001,0.663) -- (-1.011,0.591) -- (-1.019,0.518) -- (-1.024,0.442) -- (-1.028,0.366) -- (-1.029,0.288);
  \draw[band] (-1.029,0.288) -- (-1.736,0.000);
  \draw[suture,densely dotted,line width=0.7pt] (-0.123,1.286) -- (-0.110,1.281) -- (-0.097,1.278) -- (-0.083,1.276) -- (-0.069,1.275) -- (-0.054,1.276) -- (-0.039,1.278) -- (-0.024,1.282) -- (-0.009,1.287) -- (0.007,1.293) -- (0.022,1.300) -- (0.037,1.309) -- (0.052,1.319) -- (0.067,1.330) -- (0.081,1.342) -- (0.095,1.355) -- (0.108,1.369) -- (0.121,1.384) -- (0.133,1.399) -- (0.144,1.415) -- (0.154,1.432) -- (0.163,1.449) -- (0.171,1.466) -- (0.178,1.484) -- (0.184,1.501) -- (0.189,1.519) -- (0.193,1.537) -- (0.195,1.554) -- (0.197,1.571) -- (0.197,1.587) -- (0.196,1.603) -- (0.193,1.619) -- (0.190,1.633) -- (0.185,1.647) -- (0.179,1.660) -- (0.172,1.672) -- (0.164,1.683) -- (0.155,1.692) -- (0.145,1.701) -- (0.134,1.708) -- (0.123,1.714);
  \draw[suture] (0.123,1.714) -- (0.110,1.719) -- (0.097,1.722) -- (0.083,1.724) -- (0.069,1.725) -- (0.054,1.724) -- (0.039,1.722) -- (0.024,1.718) -- (0.009,1.713) -- (-0.007,1.707) -- (-0.022,1.700) -- (-0.037,1.691) -- (-0.052,1.681) -- (-0.067,1.670) -- (-0.081,1.658) -- (-0.095,1.645) -- (-0.108,1.631) -- (-0.121,1.616) -- (-0.133,1.601) -- (-0.144,1.585) -- (-0.154,1.568) -- (-0.163,1.551) -- (-0.171,1.534) -- (-0.178,1.516) -- (-0.184,1.499) -- (-0.189,1.481) -- (-0.193,1.463) -- (-0.195,1.446) -- (-0.197,1.429) -- (-0.197,1.413) -- (-0.196,1.397) -- (-0.193,1.381) -- (-0.190,1.367) -- (-0.185,1.353) -- (-0.179,1.340) -- (-0.172,1.328) -- (-0.164,1.317) -- (-0.155,1.308) -- (-0.145,1.299) -- (-0.134,1.292) -- (-0.123,1.286);
  \node[anchor=south] at (0.000,1.710) {$\gamma_1$};
  \node[anchor=south east,inner sep=1.5pt] at (-1.418,0.129) {$\zeta_+$};
  \node[anchor=north west,inner sep=1.5pt] at (1.347,-0.158) {$\zeta_-$};
  \node[anchor=north] at (0.000,0.000) {$\gamma$};
  \node at (2.447,0.497) {$R_+$};
  \node at (-2.433,-0.483) {$R_-$};
\end{scope}
\begin{scope}[shift={(0.00,-3.55)}]
  \node[anchor=west,font=\small\bfseries] at (-3.0,2.22) {(c) After the band sums};
  \fill[blueacc!16] (-2.500,0.000) -- (-2.055,0.000) .. controls (-1.795,0.000) and (-1.521,0.190) .. (-0.953,0.422) -- (-0.953,0.422) -- (-0.926,0.432) -- (-0.898,0.441) -- (-0.869,0.448) -- (-0.838,0.455) -- (-0.808,0.459) -- (-0.778,0.463) -- (-0.750,0.464) -- (-0.722,0.464) -- (-0.696,0.463) -- (-0.673,0.460) -- (-0.653,0.455) -- (-0.635,0.448) -- (-0.621,0.441) -- (-0.610,0.432) -- (-0.604,0.422) -- (-0.601,0.411) -- (-0.602,0.399) -- (-0.607,0.387) -- (-0.616,0.374) -- (-0.629,0.362) -- (-0.645,0.349) -- (-0.664,0.337) -- (-0.686,0.325) -- (-0.711,0.314) -- (-0.711,0.314) .. controls (-1.134,0.141) and (-1.445,0.000) .. (-1.185,0.000) -- (1.185,0.000) .. controls (1.445,0.000) and (1.134,-0.141) .. (0.711,-0.314) -- (0.711,-0.314) -- (0.738,-0.304) -- (0.766,-0.295) -- (0.795,-0.288) -- (0.826,-0.281) -- (0.856,-0.277) -- (0.886,-0.273) -- (0.914,-0.272) -- (0.942,-0.272) -- (0.968,-0.273) -- (0.991,-0.276) -- (1.011,-0.281) -- (1.029,-0.288) -- (1.043,-0.295) -- (1.054,-0.304) -- (1.060,-0.314) -- (1.063,-0.325) -- (1.062,-0.337) -- (1.057,-0.349) -- (1.048,-0.362) -- (1.035,-0.374) -- (1.019,-0.387) -- (1.000,-0.399) -- (0.978,-0.411) -- (0.953,-0.422) -- (0.953,-0.422) .. controls (1.521,-0.190) and (1.795,0.000) .. (2.055,0.000) -- (2.500,0.000) -- (3.144,0.644) -- (-1.856,0.644) -- cycle;
  \draw[black!45,line width=0.4pt] (-3.144,-0.644) -- (1.856,-0.644) -- (3.144,0.644) -- (-1.856,0.644) -- cycle;
  \draw[suture] (-2.500,0.000) -- (-2.055,0.000) .. controls (-1.795,0.000) and (-1.521,0.190) .. (-0.953,0.422);
  \draw[suture] (-0.711,0.314) .. controls (-1.134,0.141) and (-1.445,0.000) .. (-1.185,0.000) -- (1.185,0.000) .. controls (1.445,0.000) and (1.134,-0.141) .. (0.711,-0.314);
  \draw[suture] (0.953,-0.422) .. controls (1.521,-0.190) and (1.795,0.000) .. (2.055,0.000) -- (2.500,0.000);
  \fill[white] (1.063,-0.328) -- (1.062,-0.242) -- (1.058,-0.156) -- (1.052,-0.070) -- (1.044,0.017) -- (1.033,0.103) -- (1.020,0.189) -- (1.004,0.275) -- (0.986,0.360) -- (0.966,0.445) -- (0.944,0.528) -- (0.920,0.611) -- (0.893,0.691) -- (0.865,0.771) -- (0.835,0.848) -- (0.802,0.924) -- (0.768,0.997) -- (0.732,1.068) -- (0.695,1.137) -- (0.656,1.203) -- (0.615,1.266) -- (0.572,1.326) -- (0.528,1.384) -- (0.483,1.438) -- (0.436,1.488) -- (0.388,1.536) -- (0.338,1.579) -- (0.286,1.619) -- (0.233,1.655) -- (0.179,1.687) -- (0.123,1.714) -- (0.065,1.737) -- (0.005,1.755) -- (-0.056,1.768) -- (-0.120,1.775) -- (-0.184,1.775) -- (-0.250,1.769) -- (-0.316,1.756) -- (-0.381,1.736) -- (-0.445,1.709) -- (-0.507,1.676) -- (-0.566,1.637) -- (-0.622,1.593) -- (-0.674,1.544) -- (-0.722,1.491) -- (-0.766,1.435) -- (-0.807,1.376) -- (-0.844,1.314) -- (-0.878,1.250) -- (-0.908,1.183) -- (-0.936,1.114) -- (-0.960,1.043) -- (-0.982,0.970) -- (-1.001,0.895) -- (-1.018,0.818) -- (-1.032,0.740) -- (-1.043,0.660) -- (-1.052,0.579) -- (-1.058,0.496) -- (-1.062,0.412) -- (-1.063,0.328) -- (-1.046,0.297) -- (-0.982,0.275) -- (-0.886,0.273) -- (-0.778,0.292) -- (-0.682,0.327) -- (-0.618,0.372) -- (-0.601,0.408) -- (-0.600,0.480) -- (-0.597,0.550) -- (-0.592,0.618) -- (-0.584,0.684) -- (-0.575,0.747) -- (-0.565,0.809) -- (-0.552,0.867) -- (-0.538,0.922) -- (-0.522,0.974) -- (-0.505,1.023) -- (-0.487,1.068) -- (-0.469,1.109) -- (-0.449,1.146) -- (-0.430,1.178) -- (-0.410,1.207) -- (-0.391,1.231) -- (-0.373,1.251) -- (-0.356,1.267) -- (-0.340,1.280) -- (-0.325,1.290) -- (-0.310,1.298) -- (-0.296,1.304) -- (-0.281,1.308) -- (-0.264,1.312) -- (-0.246,1.313) -- (-0.226,1.313) -- (-0.204,1.311) -- (-0.179,1.305) -- (-0.152,1.297) -- (-0.123,1.286) -- (-0.092,1.271) -- (-0.059,1.252) -- (-0.026,1.229) -- (0.008,1.202) -- (0.043,1.172) -- (0.078,1.137) -- (0.113,1.099) -- (0.148,1.058) -- (0.183,1.013) -- (0.217,0.964) -- (0.251,0.912) -- (0.283,0.858) -- (0.315,0.800) -- (0.345,0.740) -- (0.374,0.677) -- (0.402,0.612) -- (0.428,0.545) -- (0.453,0.477) -- (0.476,0.406) -- (0.497,0.334) -- (0.516,0.261) -- (0.534,0.187) -- (0.549,0.113) -- (0.563,0.038) -- (0.575,-0.037) -- (0.584,-0.113) -- (0.591,-0.188) -- (0.597,-0.262) -- (0.600,-0.336) -- (0.601,-0.408) -- (0.618,-0.439) -- (0.682,-0.461) -- (0.778,-0.463) -- (0.886,-0.444) -- (0.982,-0.409) -- (1.046,-0.364) -- (1.063,-0.328) -- cycle;
  \fill[blueacc!16] (1.063,-0.328) -- (1.062,-0.242) -- (1.058,-0.156) -- (1.052,-0.070) -- (1.044,0.017) -- (1.033,0.103) -- (1.020,0.189) -- (1.004,0.275) -- (0.986,0.360) -- (0.966,0.445) -- (0.944,0.528) -- (0.920,0.611) -- (0.893,0.691) -- (0.865,0.771) -- (0.835,0.848) -- (0.802,0.924) -- (0.768,0.997) -- (0.732,1.068) -- (0.695,1.137) -- (0.656,1.203) -- (0.615,1.266) -- (0.572,1.326) -- (0.528,1.384) -- (0.483,1.438) -- (0.436,1.488) -- (0.388,1.536) -- (0.338,1.579) -- (0.286,1.619) -- (0.233,1.655) -- (0.179,1.687) -- (0.123,1.714) -- (0.065,1.737) -- (0.005,1.755) -- (-0.056,1.768) -- (-0.120,1.775) -- (-0.184,1.775) -- (-0.250,1.769) -- (-0.316,1.756) -- (-0.381,1.736) -- (-0.382,1.736) -- (-0.335,1.749) -- (-0.288,1.757) -- (-0.240,1.761) -- (-0.191,1.760) -- (-0.142,1.754) -- (-0.092,1.743) -- (-0.042,1.727) -- (0.008,1.706) -- (0.058,1.681) -- (0.108,1.651) -- (0.158,1.616) -- (0.207,1.577) -- (0.256,1.534) -- (0.304,1.486) -- (0.351,1.435) -- (0.397,1.379) -- (0.442,1.320) -- (0.486,1.257) -- (0.528,1.190) -- (0.569,1.121) -- (0.608,1.048) -- (0.646,0.972) -- (0.681,0.894) -- (0.715,0.814) -- (0.747,0.731) -- (0.777,0.646) -- (0.805,0.560) -- (0.831,0.472) -- (0.854,0.382) -- (0.875,0.292) -- (0.893,0.201) -- (0.909,0.110) -- (0.923,0.018) -- (0.934,-0.074) -- (0.943,-0.165) -- (0.949,-0.257) -- (0.952,-0.347) -- (0.953,-0.422) -- cycle;
  \fill[blueacc!16] (-0.304,1.300) -- (-0.337,1.285) -- (-0.370,1.265) -- (-0.401,1.243) -- (-0.431,1.216) -- (-0.460,1.187) -- (-0.488,1.154) -- (-0.514,1.118) -- (-0.539,1.079) -- (-0.563,1.037) -- (-0.585,0.992) -- (-0.605,0.945) -- (-0.624,0.894) -- (-0.641,0.842) -- (-0.656,0.787) -- (-0.670,0.729) -- (-0.681,0.670) -- (-0.691,0.609) -- (-0.699,0.546) -- (-0.705,0.481) -- (-0.709,0.415) -- (-0.711,0.348) -- (-0.601,0.432) -- (-0.599,0.503) -- (-0.595,0.572) -- (-0.589,0.640) -- (-0.582,0.705) -- (-0.572,0.768) -- (-0.561,0.828) -- (-0.547,0.886) -- (-0.533,0.940) -- (-0.517,0.991) -- (-0.500,1.038) -- (-0.481,1.082) -- (-0.462,1.122) -- (-0.443,1.157) -- (-0.423,1.188) -- (-0.404,1.215) -- (-0.385,1.238) -- (-0.367,1.256) -- (-0.350,1.272) -- (-0.335,1.284) -- (-0.320,1.293) -- (-0.305,1.300) -- (-0.303,1.301) -- cycle;
  \draw[black!60,line width=0.5pt] (1.063,-0.328) -- (1.062,-0.242) -- (1.058,-0.156) -- (1.052,-0.070) -- (1.044,0.017) -- (1.033,0.103) -- (1.020,0.189) -- (1.004,0.275) -- (0.986,0.360) -- (0.966,0.445) -- (0.944,0.528) -- (0.920,0.611) -- (0.893,0.691) -- (0.865,0.771) -- (0.835,0.848) -- (0.802,0.924) -- (0.768,0.997) -- (0.732,1.068) -- (0.695,1.137) -- (0.656,1.203) -- (0.615,1.266) -- (0.572,1.326) -- (0.528,1.384) -- (0.483,1.438) -- (0.436,1.488) -- (0.388,1.536) -- (0.338,1.579) -- (0.286,1.619) -- (0.233,1.655) -- (0.179,1.687) -- (0.123,1.714) -- (0.065,1.737) -- (0.005,1.755) -- (-0.056,1.768) -- (-0.120,1.775) -- (-0.184,1.775) -- (-0.250,1.769) -- (-0.316,1.756) -- (-0.381,1.736) -- (-0.445,1.709) -- (-0.507,1.676) -- (-0.566,1.637) -- (-0.622,1.593) -- (-0.674,1.544) -- (-0.722,1.491) -- (-0.766,1.435) -- (-0.807,1.376) -- (-0.844,1.314) -- (-0.878,1.250) -- (-0.908,1.183) -- (-0.936,1.114) -- (-0.960,1.043) -- (-0.982,0.970) -- (-1.001,0.895) -- (-1.018,0.818) -- (-1.032,0.740) -- (-1.043,0.660) -- (-1.052,0.579) -- (-1.058,0.496) -- (-1.062,0.412) -- (-1.063,0.328);
  \draw[black!60,line width=0.5pt] (0.601,-0.408) -- (0.600,-0.336) -- (0.597,-0.262) -- (0.591,-0.188) -- (0.584,-0.113) -- (0.575,-0.037) -- (0.563,0.038) -- (0.549,0.113) -- (0.534,0.187) -- (0.516,0.261) -- (0.497,0.334) -- (0.476,0.406) -- (0.453,0.477) -- (0.428,0.545) -- (0.402,0.612) -- (0.374,0.677) -- (0.345,0.740) -- (0.315,0.800) -- (0.283,0.858) -- (0.251,0.912) -- (0.217,0.964) -- (0.183,1.013) -- (0.148,1.058) -- (0.113,1.099) -- (0.078,1.137) -- (0.043,1.172) -- (0.008,1.202) -- (-0.026,1.229) -- (-0.059,1.252) -- (-0.092,1.271) -- (-0.123,1.286) -- (-0.152,1.297) -- (-0.179,1.305) -- (-0.204,1.311) -- (-0.226,1.313) -- (-0.246,1.313) -- (-0.264,1.312) -- (-0.281,1.308) -- (-0.296,1.304) -- (-0.310,1.298) -- (-0.325,1.290) -- (-0.340,1.280) -- (-0.356,1.267) -- (-0.373,1.251) -- (-0.391,1.231) -- (-0.410,1.207) -- (-0.430,1.178) -- (-0.449,1.146) -- (-0.469,1.109) -- (-0.487,1.068) -- (-0.505,1.023) -- (-0.522,0.974) -- (-0.538,0.922) -- (-0.552,0.867) -- (-0.565,0.809) -- (-0.575,0.747) -- (-0.584,0.684) -- (-0.592,0.618) -- (-0.597,0.550) -- (-0.600,0.480) -- (-0.601,0.408);
  \draw[black!60,line width=0.5pt] (1.063,-0.328) -- (1.062,-0.335) -- (1.060,-0.342) -- (1.057,-0.349) -- (1.052,-0.357) -- (1.046,-0.364) -- (1.038,-0.372) -- (1.029,-0.379) -- (1.019,-0.387) -- (1.008,-0.394) -- (0.995,-0.402) -- (0.982,-0.409) -- (0.968,-0.415) -- (0.953,-0.422) -- (0.937,-0.428) -- (0.920,-0.434) -- (0.903,-0.439) -- (0.886,-0.444) -- (0.868,-0.448) -- (0.850,-0.452) -- (0.832,-0.456) -- (0.814,-0.459) -- (0.796,-0.461) -- (0.778,-0.463) -- (0.761,-0.464) -- (0.744,-0.465) -- (0.727,-0.465) -- (0.711,-0.464) -- (0.696,-0.463) -- (0.682,-0.461) -- (0.669,-0.459) -- (0.656,-0.456) -- (0.645,-0.452) -- (0.635,-0.448) -- (0.626,-0.444) -- (0.618,-0.439) -- (0.612,-0.434) -- (0.607,-0.428) -- (0.604,-0.422) -- (0.602,-0.415) -- (0.601,-0.408);
  \draw[black!60,line width=0.5pt] (-1.063,0.328) -- (-1.062,0.321) -- (-1.060,0.314) -- (-1.057,0.308) -- (-1.052,0.302) -- (-1.046,0.297) -- (-1.038,0.292) -- (-1.029,0.288) -- (-1.019,0.284) -- (-1.008,0.280) -- (-0.995,0.277) -- (-0.982,0.275) -- (-0.968,0.273) -- (-0.953,0.272) -- (-0.937,0.271) -- (-0.920,0.271) -- (-0.903,0.272) -- (-0.886,0.273) -- (-0.868,0.275) -- (-0.850,0.277) -- (-0.832,0.280) -- (-0.814,0.284) -- (-0.796,0.288) -- (-0.778,0.292) -- (-0.761,0.297) -- (-0.744,0.302) -- (-0.727,0.308) -- (-0.711,0.314) -- (-0.696,0.321) -- (-0.682,0.327) -- (-0.669,0.334) -- (-0.656,0.342) -- (-0.645,0.349) -- (-0.635,0.357) -- (-0.626,0.364) -- (-0.618,0.372) -- (-0.612,0.379) -- (-0.607,0.387) -- (-0.604,0.394) -- (-0.602,0.401) -- (-0.601,0.408);
  \draw[suturehidden] (1.185,0.000) .. controls (1.445,0.000) and (1.134,-0.141) .. (0.711,-0.314);
  \draw[suturehidden] (-0.412,1.724) -- (-0.457,1.703) -- (-0.500,1.677) -- (-0.542,1.647) -- (-0.582,1.612) -- (-0.621,1.572) -- (-0.658,1.528) -- (-0.693,1.481) -- (-0.726,1.429) -- (-0.758,1.373) -- (-0.787,1.313) -- (-0.814,1.250) -- (-0.839,1.184) -- (-0.861,1.114) -- (-0.881,1.041) -- (-0.899,0.966) -- (-0.914,0.888) -- (-0.927,0.807) -- (-0.937,0.725) -- (-0.945,0.640) -- (-0.950,0.554) -- (-0.953,0.466) -- (-0.953,0.422);
  \draw[suture] (0.953,-0.422) -- (0.952,-0.332) -- (0.948,-0.241) -- (0.942,-0.150) -- (0.933,-0.059) -- (0.921,0.033) -- (0.907,0.125) -- (0.890,0.216) -- (0.871,0.307) -- (0.850,0.397) -- (0.826,0.486) -- (0.801,0.574) -- (0.772,0.660) -- (0.742,0.745) -- (0.710,0.827) -- (0.676,0.907) -- (0.640,0.985) -- (0.602,1.060) -- (0.562,1.132) -- (0.521,1.202) -- (0.478,1.267) -- (0.434,1.330) -- (0.389,1.389) -- (0.343,1.444) -- (0.296,1.495) -- (0.248,1.542) -- (0.199,1.584) -- (0.150,1.622) -- (0.100,1.656) -- (0.050,1.685) -- (0.000,1.710) -- (-0.050,1.730) -- (-0.100,1.745) -- (-0.150,1.755) -- (-0.199,1.760) -- (-0.248,1.761) -- (-0.296,1.756) -- (-0.343,1.747) -- (-0.389,1.733) -- (-0.404,1.727);
  \draw[suturehidden] (0.711,-0.314) -- (0.710,-0.246) -- (0.707,-0.177) -- (0.702,-0.107) -- (0.695,-0.038) -- (0.686,0.032) -- (0.676,0.102) -- (0.663,0.172) -- (0.649,0.241) -- (0.633,0.309) -- (0.615,0.376) -- (0.595,0.443) -- (0.574,0.508) -- (0.551,0.571) -- (0.527,0.633) -- (0.501,0.694) -- (0.474,0.752) -- (0.446,0.808) -- (0.416,0.862) -- (0.385,0.914) -- (0.354,0.963) -- (0.321,1.009) -- (0.287,1.053) -- (0.253,1.093) -- (0.218,1.131) -- (0.183,1.166) -- (0.147,1.197) -- (0.110,1.225) -- (0.074,1.250) -- (0.037,1.272) -- (0.000,1.290) -- (-0.037,1.305) -- (-0.074,1.316) -- (-0.110,1.323) -- (-0.147,1.327) -- (-0.183,1.327) -- (-0.218,1.324) -- (-0.253,1.317) -- (-0.287,1.307) -- (-0.299,1.303);
  \draw[suture] (-0.304,1.300) -- (-0.337,1.285) -- (-0.370,1.265) -- (-0.401,1.243) -- (-0.431,1.216) -- (-0.460,1.187) -- (-0.488,1.154) -- (-0.514,1.118) -- (-0.539,1.079) -- (-0.563,1.037) -- (-0.585,0.992) -- (-0.605,0.945) -- (-0.624,0.894) -- (-0.641,0.842) -- (-0.656,0.787) -- (-0.670,0.729) -- (-0.681,0.670) -- (-0.691,0.609) -- (-0.699,0.546) -- (-0.705,0.481) -- (-0.709,0.415) -- (-0.711,0.348) -- (-0.711,0.314);
  \draw[amberacc,line width=1.0pt] (0.123,1.714) -- (0.110,1.719) -- (0.097,1.722) -- (0.083,1.724) -- (0.069,1.725) -- (0.054,1.724) -- (0.039,1.722) -- (0.024,1.718) -- (0.009,1.713) -- (-0.007,1.707) -- (-0.022,1.700) -- (-0.037,1.691) -- (-0.052,1.681) -- (-0.067,1.670) -- (-0.081,1.658) -- (-0.095,1.645) -- (-0.108,1.631) -- (-0.121,1.616) -- (-0.133,1.601) -- (-0.144,1.585) -- (-0.154,1.568) -- (-0.163,1.551) -- (-0.171,1.534) -- (-0.178,1.516) -- (-0.184,1.499) -- (-0.189,1.481) -- (-0.193,1.463) -- (-0.195,1.446) -- (-0.197,1.429) -- (-0.197,1.413) -- (-0.196,1.397) -- (-0.193,1.381) -- (-0.190,1.367) -- (-0.185,1.353) -- (-0.179,1.340) -- (-0.172,1.328) -- (-0.164,1.317) -- (-0.155,1.308) -- (-0.145,1.299) -- (-0.134,1.292) -- (-0.123,1.286);
  \node[pt,minimum size=2.8pt] at (0.000,1.710) {};
  \node[anchor=south] at (0.000,1.710) {$\gamma_1$};
  \node[anchor=north] at (0.000,0.000) {$\Gamma_0$};
  \node at (2.447,0.497) {$R_+$};
  \node at (-2.433,-0.483) {$R_-$};
\end{scope}
\begin{scope}[shift={(6.55,-3.55)}]
  \node[anchor=west,font=\small\bfseries] at (-3.0,2.22) {(d) After $n=2$ twists};
  \fill[blueacc!16] (-2.500,0.000) -- (-2.055,0.000) .. controls (-1.795,0.000) and (-1.521,0.190) .. (-0.953,0.422) -- (-0.953,0.422) -- (-0.926,0.432) -- (-0.898,0.441) -- (-0.869,0.448) -- (-0.838,0.455) -- (-0.808,0.459) -- (-0.778,0.463) -- (-0.750,0.464) -- (-0.722,0.464) -- (-0.696,0.463) -- (-0.673,0.460) -- (-0.653,0.455) -- (-0.635,0.448) -- (-0.621,0.441) -- (-0.610,0.432) -- (-0.604,0.422) -- (-0.601,0.411) -- (-0.602,0.399) -- (-0.607,0.387) -- (-0.616,0.374) -- (-0.629,0.362) -- (-0.645,0.349) -- (-0.664,0.337) -- (-0.686,0.325) -- (-0.711,0.314) -- (-0.711,0.314) .. controls (-1.134,0.141) and (-1.445,0.000) .. (-1.185,0.000) -- (1.185,0.000) .. controls (1.445,0.000) and (1.134,-0.141) .. (0.711,-0.314) -- (0.711,-0.314) -- (0.738,-0.304) -- (0.766,-0.295) -- (0.795,-0.288) -- (0.826,-0.281) -- (0.856,-0.277) -- (0.886,-0.273) -- (0.914,-0.272) -- (0.942,-0.272) -- (0.968,-0.273) -- (0.991,-0.276) -- (1.011,-0.281) -- (1.029,-0.288) -- (1.043,-0.295) -- (1.054,-0.304) -- (1.060,-0.314) -- (1.063,-0.325) -- (1.062,-0.337) -- (1.057,-0.349) -- (1.048,-0.362) -- (1.035,-0.374) -- (1.019,-0.387) -- (1.000,-0.399) -- (0.978,-0.411) -- (0.953,-0.422) -- (0.953,-0.422) .. controls (1.521,-0.190) and (1.795,0.000) .. (2.055,0.000) -- (2.500,0.000) -- (3.144,0.644) -- (-1.856,0.644) -- cycle;
  \draw[black!45,line width=0.4pt] (-3.144,-0.644) -- (1.856,-0.644) -- (3.144,0.644) -- (-1.856,0.644) -- cycle;
  \draw[suture] (-2.500,0.000) -- (-2.055,0.000) .. controls (-1.795,0.000) and (-1.521,0.190) .. (-0.953,0.422);
  \draw[suture] (-0.711,0.314) .. controls (-1.134,0.141) and (-1.445,0.000) .. (-1.185,0.000) -- (1.185,0.000) .. controls (1.445,0.000) and (1.134,-0.141) .. (0.711,-0.314);
  \draw[suture] (0.953,-0.422) .. controls (1.521,-0.190) and (1.795,0.000) .. (2.055,0.000) -- (2.500,0.000);
  \fill[white] (1.063,-0.328) -- (1.062,-0.242) -- (1.058,-0.156) -- (1.052,-0.070) -- (1.044,0.017) -- (1.033,0.103) -- (1.020,0.189) -- (1.004,0.275) -- (0.986,0.360) -- (0.966,0.445) -- (0.944,0.528) -- (0.920,0.611) -- (0.893,0.691) -- (0.865,0.771) -- (0.835,0.848) -- (0.802,0.924) -- (0.768,0.997) -- (0.732,1.068) -- (0.695,1.137) -- (0.656,1.203) -- (0.615,1.266) -- (0.572,1.326) -- (0.528,1.384) -- (0.483,1.438) -- (0.436,1.488) -- (0.388,1.536) -- (0.338,1.579) -- (0.286,1.619) -- (0.233,1.655) -- (0.179,1.687) -- (0.123,1.714) -- (0.065,1.737) -- (0.005,1.755) -- (-0.056,1.768) -- (-0.120,1.775) -- (-0.184,1.775) -- (-0.250,1.769) -- (-0.316,1.756) -- (-0.381,1.736) -- (-0.445,1.709) -- (-0.507,1.676) -- (-0.566,1.637) -- (-0.622,1.593) -- (-0.674,1.544) -- (-0.722,1.491) -- (-0.766,1.435) -- (-0.807,1.376) -- (-0.844,1.314) -- (-0.878,1.250) -- (-0.908,1.183) -- (-0.936,1.114) -- (-0.960,1.043) -- (-0.982,0.970) -- (-1.001,0.895) -- (-1.018,0.818) -- (-1.032,0.740) -- (-1.043,0.660) -- (-1.052,0.579) -- (-1.058,0.496) -- (-1.062,0.412) -- (-1.063,0.328) -- (-1.046,0.297) -- (-0.982,0.275) -- (-0.886,0.273) -- (-0.778,0.292) -- (-0.682,0.327) -- (-0.618,0.372) -- (-0.601,0.408) -- (-0.600,0.480) -- (-0.597,0.550) -- (-0.592,0.618) -- (-0.584,0.684) -- (-0.575,0.747) -- (-0.565,0.809) -- (-0.552,0.867) -- (-0.538,0.922) -- (-0.522,0.974) -- (-0.505,1.023) -- (-0.487,1.068) -- (-0.469,1.109) -- (-0.449,1.146) -- (-0.430,1.178) -- (-0.410,1.207) -- (-0.391,1.231) -- (-0.373,1.251) -- (-0.356,1.267) -- (-0.340,1.280) -- (-0.325,1.290) -- (-0.310,1.298) -- (-0.296,1.304) -- (-0.281,1.308) -- (-0.264,1.312) -- (-0.246,1.313) -- (-0.226,1.313) -- (-0.204,1.311) -- (-0.179,1.305) -- (-0.152,1.297) -- (-0.123,1.286) -- (-0.092,1.271) -- (-0.059,1.252) -- (-0.026,1.229) -- (0.008,1.202) -- (0.043,1.172) -- (0.078,1.137) -- (0.113,1.099) -- (0.148,1.058) -- (0.183,1.013) -- (0.217,0.964) -- (0.251,0.912) -- (0.283,0.858) -- (0.315,0.800) -- (0.345,0.740) -- (0.374,0.677) -- (0.402,0.612) -- (0.428,0.545) -- (0.453,0.477) -- (0.476,0.406) -- (0.497,0.334) -- (0.516,0.261) -- (0.534,0.187) -- (0.549,0.113) -- (0.563,0.038) -- (0.575,-0.037) -- (0.584,-0.113) -- (0.591,-0.188) -- (0.597,-0.262) -- (0.600,-0.336) -- (0.601,-0.408) -- (0.618,-0.439) -- (0.682,-0.461) -- (0.778,-0.463) -- (0.886,-0.444) -- (0.982,-0.409) -- (1.046,-0.364) -- (1.063,-0.328) -- cycle;
  \fill[blueacc!16] (0.233,1.655) -- (0.179,1.687) -- (0.123,1.714) -- (0.065,1.737) -- (0.005,1.755) -- (-0.056,1.768) -- (-0.120,1.775) -- (-0.184,1.775) -- (-0.250,1.769) -- (-0.316,1.756) -- (-0.381,1.736) -- (-0.450,1.707) -- (-0.550,1.643) -- (-0.633,1.561) -- (-0.694,1.469) -- (-0.734,1.374) -- (-0.755,1.283) -- (-0.759,1.200) -- (-0.753,1.125) -- (-0.739,1.060) -- (-0.723,1.002) -- (-0.707,0.950) -- (-0.694,0.901) -- (-0.684,0.853) -- (-0.678,0.804) -- (-0.677,0.753) -- (-0.680,0.698) -- (-0.686,0.639) -- (-0.695,0.577) -- (-0.702,0.514) -- (-0.707,0.448) -- (-0.710,0.382) -- (-0.711,0.314) -- (-0.600,0.468) -- (-0.597,0.538) -- (-0.593,0.606) -- (-0.586,0.673) -- (-0.577,0.737) -- (-0.567,0.799) -- (-0.554,0.857) -- (-0.540,0.913) -- (-0.525,0.966) -- (-0.508,1.015) -- (-0.491,1.061) -- (-0.472,1.102) -- (-0.453,1.140) -- (-0.433,1.173) -- (-0.414,1.202) -- (-0.395,1.227) -- (-0.376,1.248) -- (-0.359,1.264) -- (-0.342,1.278) -- (-0.327,1.288) -- (-0.312,1.297) -- (-0.332,1.293) -- (-0.366,1.305) -- (-0.391,1.340) -- (-0.397,1.397) -- (-0.378,1.470) -- (-0.327,1.549) -- (-0.246,1.622) -- (-0.141,1.679) -- (-0.021,1.708) -- (0.102,1.705) -- (0.214,1.666) -- (0.230,1.657) -- cycle;
  \fill[blueacc!16] (1.063,-0.328) -- (1.062,-0.242) -- (1.058,-0.156) -- (1.052,-0.070) -- (1.044,0.017) -- (1.033,0.103) -- (1.020,0.189) -- (1.004,0.275) -- (0.986,0.360) -- (0.966,0.445) -- (0.944,0.528) -- (0.920,0.611) -- (0.893,0.691) -- (0.865,0.771) -- (0.835,0.848) -- (0.802,0.924) -- (0.768,0.997) -- (0.732,1.068) -- (0.694,1.137) -- (0.633,1.219) -- (0.550,1.287) -- (0.450,1.336) -- (0.339,1.364) -- (0.226,1.369) -- (0.121,1.355) -- (0.035,1.327) -- (-0.025,1.294) -- (-0.055,1.265) -- (-0.054,1.248) -- (-0.020,1.225) -- (0.014,1.197) -- (0.049,1.166) -- (0.084,1.131) -- (0.119,1.093) -- (0.154,1.050) -- (0.189,1.005) -- (0.223,0.956) -- (0.256,0.904) -- (0.287,0.851) -- (0.319,0.816) -- (0.368,0.780) -- (0.428,0.740) -- (0.495,0.694) -- (0.566,0.641) -- (0.634,0.580) -- (0.699,0.513) -- (0.756,0.441) -- (0.806,0.363) -- (0.848,0.281) -- (0.881,0.196) -- (0.906,0.108) -- (0.923,0.018) -- (0.934,-0.074) -- (0.943,-0.165) -- (0.949,-0.257) -- (0.952,-0.347) -- (0.953,-0.422) -- cycle;
  \draw[black!60,line width=0.5pt] (1.063,-0.328) -- (1.062,-0.242) -- (1.058,-0.156) -- (1.052,-0.070) -- (1.044,0.017) -- (1.033,0.103) -- (1.020,0.189) -- (1.004,0.275) -- (0.986,0.360) -- (0.966,0.445) -- (0.944,0.528) -- (0.920,0.611) -- (0.893,0.691) -- (0.865,0.771) -- (0.835,0.848) -- (0.802,0.924) -- (0.768,0.997) -- (0.732,1.068) -- (0.695,1.137) -- (0.656,1.203) -- (0.615,1.266) -- (0.572,1.326) -- (0.528,1.384) -- (0.483,1.438) -- (0.436,1.488) -- (0.388,1.536) -- (0.338,1.579) -- (0.286,1.619) -- (0.233,1.655) -- (0.179,1.687) -- (0.123,1.714) -- (0.065,1.737) -- (0.005,1.755) -- (-0.056,1.768) -- (-0.120,1.775) -- (-0.184,1.775) -- (-0.250,1.769) -- (-0.316,1.756) -- (-0.381,1.736) -- (-0.445,1.709) -- (-0.507,1.676) -- (-0.566,1.637) -- (-0.622,1.593) -- (-0.674,1.544) -- (-0.722,1.491) -- (-0.766,1.435) -- (-0.807,1.376) -- (-0.844,1.314) -- (-0.878,1.250) -- (-0.908,1.183) -- (-0.936,1.114) -- (-0.960,1.043) -- (-0.982,0.970) -- (-1.001,0.895) -- (-1.018,0.818) -- (-1.032,0.740) -- (-1.043,0.660) -- (-1.052,0.579) -- (-1.058,0.496) -- (-1.062,0.412) -- (-1.063,0.328);
  \draw[black!60,line width=0.5pt] (0.601,-0.408) -- (0.600,-0.336) -- (0.597,-0.262) -- (0.591,-0.188) -- (0.584,-0.113) -- (0.575,-0.037) -- (0.563,0.038) -- (0.549,0.113) -- (0.534,0.187) -- (0.516,0.261) -- (0.497,0.334) -- (0.476,0.406) -- (0.453,0.477) -- (0.428,0.545) -- (0.402,0.612) -- (0.374,0.677) -- (0.345,0.740) -- (0.315,0.800) -- (0.283,0.858) -- (0.251,0.912) -- (0.217,0.964) -- (0.183,1.013) -- (0.148,1.058) -- (0.113,1.099) -- (0.078,1.137) -- (0.043,1.172) -- (0.008,1.202) -- (-0.026,1.229) -- (-0.059,1.252) -- (-0.092,1.271) -- (-0.123,1.286) -- (-0.152,1.297) -- (-0.179,1.305) -- (-0.204,1.311) -- (-0.226,1.313) -- (-0.246,1.313) -- (-0.264,1.312) -- (-0.281,1.308) -- (-0.296,1.304) -- (-0.310,1.298) -- (-0.325,1.290) -- (-0.340,1.280) -- (-0.356,1.267) -- (-0.373,1.251) -- (-0.391,1.231) -- (-0.410,1.207) -- (-0.430,1.178) -- (-0.449,1.146) -- (-0.469,1.109) -- (-0.487,1.068) -- (-0.505,1.023) -- (-0.522,0.974) -- (-0.538,0.922) -- (-0.552,0.867) -- (-0.565,0.809) -- (-0.575,0.747) -- (-0.584,0.684) -- (-0.592,0.618) -- (-0.597,0.550) -- (-0.600,0.480) -- (-0.601,0.408);
  \draw[black!60,line width=0.5pt] (1.063,-0.328) -- (1.062,-0.335) -- (1.060,-0.342) -- (1.057,-0.349) -- (1.052,-0.357) -- (1.046,-0.364) -- (1.038,-0.372) -- (1.029,-0.379) -- (1.019,-0.387) -- (1.008,-0.394) -- (0.995,-0.402) -- (0.982,-0.409) -- (0.968,-0.415) -- (0.953,-0.422) -- (0.937,-0.428) -- (0.920,-0.434) -- (0.903,-0.439) -- (0.886,-0.444) -- (0.868,-0.448) -- (0.850,-0.452) -- (0.832,-0.456) -- (0.814,-0.459) -- (0.796,-0.461) -- (0.778,-0.463) -- (0.761,-0.464) -- (0.744,-0.465) -- (0.727,-0.465) -- (0.711,-0.464) -- (0.696,-0.463) -- (0.682,-0.461) -- (0.669,-0.459) -- (0.656,-0.456) -- (0.645,-0.452) -- (0.635,-0.448) -- (0.626,-0.444) -- (0.618,-0.439) -- (0.612,-0.434) -- (0.607,-0.428) -- (0.604,-0.422) -- (0.602,-0.415) -- (0.601,-0.408);
  \draw[black!60,line width=0.5pt] (-1.063,0.328) -- (-1.062,0.321) -- (-1.060,0.314) -- (-1.057,0.308) -- (-1.052,0.302) -- (-1.046,0.297) -- (-1.038,0.292) -- (-1.029,0.288) -- (-1.019,0.284) -- (-1.008,0.280) -- (-0.995,0.277) -- (-0.982,0.275) -- (-0.968,0.273) -- (-0.953,0.272) -- (-0.937,0.271) -- (-0.920,0.271) -- (-0.903,0.272) -- (-0.886,0.273) -- (-0.868,0.275) -- (-0.850,0.277) -- (-0.832,0.280) -- (-0.814,0.284) -- (-0.796,0.288) -- (-0.778,0.292) -- (-0.761,0.297) -- (-0.744,0.302) -- (-0.727,0.308) -- (-0.711,0.314) -- (-0.696,0.321) -- (-0.682,0.327) -- (-0.669,0.334) -- (-0.656,0.342) -- (-0.645,0.349) -- (-0.635,0.357) -- (-0.626,0.364) -- (-0.618,0.372) -- (-0.612,0.379) -- (-0.607,0.387) -- (-0.604,0.394) -- (-0.602,0.401) -- (-0.601,0.408);
  \draw[suturehidden] (1.185,0.000) .. controls (1.445,0.000) and (1.134,-0.141) .. (0.711,-0.314);
  \draw[suturehidden] (-0.305,1.300) -- (-0.282,1.323) -- (-0.273,1.356) -- (-0.284,1.391) -- (-0.313,1.420) -- (-0.359,1.438) -- (-0.417,1.442) -- (-0.484,1.429) -- (-0.554,1.400) -- (-0.623,1.357) -- (-0.688,1.301) -- (-0.747,1.237) -- (-0.799,1.165) -- (-0.842,1.088) -- (-0.876,1.009) -- (-0.903,0.929) -- (-0.921,0.848) -- (-0.933,0.766) -- (-0.942,0.683) -- (-0.948,0.597) -- (-0.952,0.510) -- (-0.953,0.422);
  \draw[suturehidden] (0.284,0.857) -- (0.273,0.896) -- (0.282,0.943) -- (0.305,1.003) -- (0.338,1.078) -- (0.371,1.168) -- (0.393,1.271) -- (0.396,1.380) -- (0.371,1.488) -- (0.316,1.583) -- (0.246,1.647);
  \draw[suture] (0.230,1.657) -- (0.122,1.701) -- (0.000,1.710) -- (-0.122,1.686) -- (-0.230,1.633) -- (-0.316,1.562) -- (-0.371,1.483) -- (-0.396,1.408) -- (-0.393,1.348) -- (-0.371,1.309) -- (-0.338,1.294) -- (-0.310,1.298);
  \draw[suture] (0.953,-0.422) -- (0.952,-0.332) -- (0.948,-0.241) -- (0.942,-0.150) -- (0.933,-0.059) -- (0.921,0.033) -- (0.903,0.123) -- (0.876,0.211) -- (0.842,0.295) -- (0.799,0.376) -- (0.747,0.453) -- (0.688,0.525) -- (0.623,0.591) -- (0.554,0.650) -- (0.484,0.702) -- (0.417,0.747) -- (0.359,0.786) -- (0.313,0.822) -- (0.287,0.851);
  \draw[suturehidden] (-0.056,1.250) -- (-0.034,1.257) -- (0.000,1.290) -- (0.034,1.349) -- (0.056,1.427) -- (0.055,1.517) -- (0.025,1.605) -- (-0.035,1.680) -- (-0.121,1.733) -- (-0.226,1.755) -- (-0.339,1.746) -- (-0.432,1.715);
  \draw[suturehidden] (0.711,-0.314) -- (0.710,-0.246) -- (0.707,-0.177) -- (0.702,-0.107) -- (0.695,-0.038) -- (0.686,0.032) -- (0.680,0.104) -- (0.677,0.177) -- (0.678,0.253) -- (0.684,0.330) -- (0.694,0.409) -- (0.707,0.492) -- (0.723,0.577) -- (0.739,0.666) -- (0.753,0.758) -- (0.759,0.854) -- (0.755,0.951) -- (0.734,1.046) -- (0.703,1.123);
  \draw[suture] (-0.450,1.707) -- (-0.550,1.643) -- (-0.633,1.561) -- (-0.694,1.469) -- (-0.734,1.374) -- (-0.755,1.283) -- (-0.759,1.200) -- (-0.753,1.125) -- (-0.739,1.060) -- (-0.723,1.002) -- (-0.707,0.950) -- (-0.694,0.901) -- (-0.684,0.853) -- (-0.678,0.804) -- (-0.677,0.753) -- (-0.680,0.698) -- (-0.686,0.639) -- (-0.695,0.577) -- (-0.702,0.514) -- (-0.707,0.448) -- (-0.710,0.382) -- (-0.711,0.314);
  \draw[suture] (0.694,1.137) -- (0.633,1.219) -- (0.550,1.287) -- (0.450,1.336) -- (0.339,1.364) -- (0.226,1.369) -- (0.121,1.355) -- (0.035,1.327) -- (-0.025,1.294) -- (-0.055,1.265) -- (-0.058,1.251);
  \draw[amberacc,line width=1.0pt] (0.123,1.714) -- (0.110,1.719) -- (0.097,1.722) -- (0.083,1.724) -- (0.069,1.725) -- (0.054,1.724) -- (0.039,1.722) -- (0.024,1.718) -- (0.009,1.713) -- (-0.007,1.707) -- (-0.022,1.700) -- (-0.037,1.691) -- (-0.052,1.681) -- (-0.067,1.670) -- (-0.081,1.658) -- (-0.095,1.645) -- (-0.108,1.631) -- (-0.121,1.616) -- (-0.133,1.601) -- (-0.144,1.585) -- (-0.154,1.568) -- (-0.163,1.551) -- (-0.171,1.534) -- (-0.178,1.516) -- (-0.184,1.499) -- (-0.189,1.481) -- (-0.193,1.463) -- (-0.195,1.446) -- (-0.197,1.429) -- (-0.197,1.413) -- (-0.196,1.397) -- (-0.193,1.381) -- (-0.190,1.367) -- (-0.185,1.353) -- (-0.179,1.340) -- (-0.172,1.328) -- (-0.164,1.317) -- (-0.155,1.308) -- (-0.145,1.299) -- (-0.134,1.292) -- (-0.123,1.286);
  \node[pt,minimum size=2.8pt] at (0.000,1.710) {};
  \node[anchor=south] at (0.000,1.710) {$\gamma_1$};
  \node[anchor=north] at (0.000,0.000) {$\Gamma_2$};
  \node at (2.447,0.497) {$R_+$};
  \node at (-2.433,-0.483) {$R_-$};
\end{scope}
\end{tikzpicture}
\caption{Drilling out the arc $a$. We look from inside $M$, which lies above the plane; the part $R_+$ of the boundary is shaded. (b)~The arcs $\zeta_+$ and $\zeta_-$ join $\gamma_1$ to $\gamma$; dotted lines run behind the tube. (c)~The band sums along these arcs turn $\gamma\cup\gamma_1$ into $\Gamma_0$. (d)~Twisting along the meridian gives $\Gamma_n$, drawn for $n=2$ and one of the two directions. The meridian still meets the sutures in two points, one in front (dot) and one behind.}
\label{fig:drilling}
\end{figure}

Thus the growth of the two dimensions recovers $i(M,\gamma)$ and $h(M,\gamma)$. There is one arc less to remove from $M_a$ than from $M$, so by induction $i(M_a,\Gamma_n)=h(M_a,\Gamma_n)$ for all $n$. We divide by $n$, let $n\to\infty$, and obtain $i(M,\gamma)=h(M,\gamma)$. The hypothesis $H_2(M;\mathbb{Z})=0$ passes from $M$ to $M_a$, and both formulas in \eqref{eq:two-slopes} depend on it. For $i$ we need that the arc $a$ is rationally null-homologous relative to $\partial M$, and for $h$ that the Heegaard diagrams have no nonzero periodic domains. Section~\ref{sec:discussion} has an example with $H_2(M;\mathbb{Z})\ne0$ in which the formula for $h$ fails.

\emph{The two growth formulas.} These are the large-twist limits of Sections~\ref{sec:drilling} and~\ref{sec:winding}. The formula for $i$ follows from an exact triangle of Li and Ye. The formula for $h$ is the main new step. A surgery argument for Heegaard Floer homology is available over $\mathbb{F}_2$ \cite[\S4]{LY24}, but we need the formula over $\mathbb{C}$, where signs matter.

We therefore count holomorphic triangles with signs, for each $n$ in one Heegaard triple in which one curve winds $n$ times around another. Up to a bounded number of generators, the chain complex of $(M_a,\Gamma_n)$ splits into $n-O(1)$ pieces, and the generators of each piece correspond to those of a fixed complex that computes $\SFH(M,\gamma;\mathbb{C})$. The triangle map between a piece and this complex has a triangular matrix with entries $\pm1$ on the diagonal, so it is an isomorphism (Figure~\ref{fig:winding}).

Table~\ref{tab:inputs} lists what each step takes from other papers. The comparison theorems of \cite{BLSY26} and \cite{Jia26} enter the proof of $i=h$ at one place only, in Lemma~\ref{lem:alex-graded-knot}. Both papers are recent preprints, and we use their theorems as stated.

\begin{table}[!b]
\centering
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.225\textwidth}>{\raggedright\arraybackslash}p{0.20\textwidth}>{\raggedright\arraybackslash}p{0.50\textwidth}@{}}
\toprule
Step & Proved in & Results used from other papers\\
\midrule
Knots in $S^3$, in each Alexander grading & Lemma~\ref{lem:alex-graded-knot} & \cite[Theorem~1.6]{BLSY26}$^{*}$ and \cite[Theorem~1.3]{Jia26}$^{*}$\\
Handlebodies & Lemma~\ref{lem:handlebody-to-seifert}, Theorem~\ref{thm:handlebody}, Appendix~\ref{app:handles} & partial open books and contact handles \cite{EO08,HKM09,BS16b,JZ20}; product disks \cite{Juh06}; decomposition along a Seifert surface \cite{Juh08,LY22,LY24}, \cite[Lemma~2.13]{BLSY26}$^{*}$\\
Drilling & Lemmas~\ref{lem:connected-reduction} and~\ref{lem:vertical-drilling} & contact $1$-handles \cite{BS16b,Juh06}\\
Growth of $i$ & Lemma~\ref{lem:shi-slope} & the exact triangle of \cite{LY22,LY24}\\
Growth of $h$ & Theorem~\ref{thm:sfh-slope}, Appendix~\ref{app:triangle} & twisted sutures \cite{LY24}; contact handles \cite{BS16b}; holomorphic disks \cite{Juh06,OS04a}; Heegaard triples \cite{Juh16}; signs \cite{AM25}$^{*}$; symmetric products \cite{KS06,Per08}\\
Induction & Section~\ref{sec:main-proof} & \cite[Corollary~1.2]{Jia26}$^{*}$, only for the collapse of the spectral sequence\\
Closed manifolds and knots & Section~\ref{sec:main-proof} & sutured descriptions of $I^\#$, $\KHI$, $\HFhat$, and $\HFKhat$ \cite{KM10b,LY22,Juh06}; signs \cite{AM25}$^{*}$\\
\bottomrule
\end{tabular}
\smallskip
\caption{The steps of the proof and what they use. An asterisk marks a preprint.}
\label{tab:inputs}
\end{table}

\subsection*{Subsequent work}
After the first version of this paper appeared on Zenodo, Baldwin, Li, Sivek, and Ye \cite{BLSY26b} posted a note proving the same main theorem (see Footnote~1 for the dates). That theorem and its proof were already in our first version, along with the corresponding result for knots in rational homology three-spheres. The main step in our proof is a growth formula for Heegaard Floer homology over the complex numbers. We prove this formula in detail, whereas the note states that the corresponding step in its argument is similar to the case of instanton homology. On the other hand, the note proves a theorem about representations of the fundamental group that was not in our first version.

More precisely, the isomorphism in our Theorem~\ref{thm:main-sutured} is proved in the note as \cite[Theorem~1.1]{BLSY26b}, and the one in our Theorem~\ref{thm:qhs3} as \cite[Corollary~1.2]{BLSY26b}, with the same conclusion about L-spaces. The theorem on representations is \cite[Corollary~1.3]{BLSY26b}: if a rational homology three-sphere satisfies the finiteness condition mentioned before Corollary~\ref{cor:reps}, and every homomorphism from its fundamental group to $SU(2)$ has abelian image, then it is a Heegaard Floer L-space over $\mathbb{C}$. Our Corollary~\ref{cor:reps} is a special case, stated in contrapositive form. The note does not state our Theorem~\ref{thm:knots} or the collapse of the spectral sequence in Theorem~\ref{thm:main-sutured}. However, both papers prove the isomorphism in Theorem~\ref{thm:main-sutured}, and each of these statements follows directly from it.

The two proofs follow the same plan, and, as far as we know, the authors of the note found theirs independently. Both drill out arcs one at a time until a handlebody remains, twisting the sutures at each step as in \cite{LY22,LY24}, and then pass to a knot in $S^3$ by means of contact handles and a Seifert surface. For knots in $S^3$, both papers rely in the same way on theorems from two recent preprints, \cite[Theorem~1.6]{BLSY26} and \cite[Theorem~1.3]{Jia26}; the authors of the note stress that their results depend on Jia's theorem. In the drilling step, both papers use the same surgery exact triangle for instanton homology, in which one of the maps is surjective once the sutures have been twisted sufficiently many times. According to the note, a similar argument shows that the analogous map in Heegaard Floer homology is surjective. We instead establish the growth rate of $h$ in \eqref{eq:two-slopes} by counting holomorphic triangles with signs (Theorem~\ref{thm:sfh-slope}).
\section{The Handlebody Base Case}\label{sec:handlebody}

In this section we prove that $i=h$ for every connected balanced sutured handlebody. We attach handles that change neither homology until the handlebody has become the complement of a Seifert surface $\Sigma$ of a knot $K\subset S^3$. In both theories the homology of this complement is the piece of the knot homology of $K$ in Alexander grading $g(\Sigma)$. We therefore need the comparison for knots in $S^3$ in each Alexander grading, and we begin with it.

\begin{lemma}[Alexander-graded equality for knots in $S^3$]\label{lem:alex-graded-knot}
For every knot $K \subset S^3$ and every integer $s \in \mathbb{Z}$,
\begin{equation}\label{eq:alex-graded-knot}
\dim_{\mathbb{C}} \KHI(K, s) = \dim_{\mathbb{C}} \HFKhat(S^3, K, s; \mathbb{C}).
\end{equation}
\end{lemma}

\begin{proof}
By \cite[Theorem~1.6]{BLSY26}, for every sufficiently large integer $n$ there is a spectral sequence over $\mathbb{C}$ preserving the Alexander grading,
\[
\HFKhat(S^3, K; \mathbb{C}) \otimes W^{\otimes n} \Longrightarrow \KHI(K) \otimes W^{\otimes n},
\]
where $W = \mathbb{C}_{(0,0)} \oplus \mathbb{C}_{(-1,-1)}$ has one summand in Alexander grading $0$ and one in Alexander grading $-1$ \cite[(1.12)--(1.13)]{BLSY26}. (For knots in $S^3$ there is a unique weak equivalence class of sign assignments, as noted in the proof of \cite[Theorem~1.6]{BLSY26}, so the Alexander-graded complex dimensions of $\HFKhat(S^3, K; \mathbb{C})$ are independent of the coherent orientation convention.) By \cite[Theorem~1.3]{Jia26}, the total complex dimensions agree:
\[
\dim_{\mathbb{C}} \KHI(K) = \dim_{\mathbb{C}} \HFKhat(S^3, K; \mathbb{C}).
\]
Consequently, the source and target of the stabilized spectral sequence have the same finite total dimension $2^n \dim_{\mathbb{C}} \KHI(K)$, so every higher differential vanishes and the spectral sequence collapses to an Alexander-graded isomorphism
\[
\HFKhat(S^3, K; \mathbb{C}) \otimes W^{\otimes n} \cong \KHI(K) \otimes W^{\otimes n}.
\]
Taking Alexander-graded Poincar\'e polynomials in $\mathbb{Z}[t^{\pm 1}]$ gives
\[
(1 + t^{-1})^n \sum_{s \in \mathbb{Z}} \bigl(\dim_{\mathbb{C}} \HFKhat(S^3, K, s; \mathbb{C})\bigr)\, t^s
= (1 + t^{-1})^n \sum_{s \in \mathbb{Z}} \bigl(\dim_{\mathbb{C}} \KHI(K, s)\bigr)\, t^s.
\]
Since $\mathbb{Z}[t^{\pm 1}]$ is an integral domain and $(1 + t^{-1})^n \neq 0$, canceling $(1 + t^{-1})^n$ yields \eqref{eq:alex-graded-knot} for every $s \in \mathbb{Z}$ (as explicitly noted in \cite[\S1 and \S16.5, p.~88]{Jia26}).
\end{proof}

\begin{lemma}[Reducing a balanced sutured handlebody to a Seifert surface complement]\label{lem:handlebody-to-seifert}
Let $(H, \gamma)$ be a connected balanced sutured handlebody. Then there exist a knot $K \subset S^3$, a compact connected oriented Seifert surface $\Sigma \subset S^3$ with $\partial \Sigma = K$, and a finite collection of pairwise disjoint contact $1$-handles attached to $(H, \gamma)$ whose result is diffeomorphic as a balanced sutured manifold to the Seifert surface complement $S^3(\Sigma) = (S^3 \setminus \interior(\Sigma \times [-1,1]),\, \partial \Sigma \times \{0\})$. In particular,
\begin{equation}\label{eq:handlebody-transfer-inv}
\dim_{\mathbb{C}} \SHI(H, \gamma) = \dim_{\mathbb{C}} \SHI(S^3(\Sigma))
\qquad\text{and}\qquad
\dim_{\mathbb{C}} \SFH(H, \gamma; \mathbb{C}) = \dim_{\mathbb{C}} \SFH(S^3(\Sigma); \mathbb{C}).
\end{equation}
\end{lemma}

The proof is in Appendix~\ref{app:handles}. Its idea is the following (Figure~\ref{fig:handles}). We place $H$ in $S^3$ as a standard handlebody, so that its complement is a handlebody as well. A partial open book decomposition builds this complement from its thickened page $U_1$ by attaching contact $2$-handles, and after stabilizing we may assume that the boundary of the page is connected. Each $2$-handle is a ball that touches both $U_1$ and $H$. Seen from $H$, the same ball is a contact $1$-handle. After we have attached all these $1$-handles to $H$, only $U_1$ remains on the other side, so $H$ has become the complement of a Seifert surface. Contact $1$-handles change neither homology, and this gives \eqref{eq:handlebody-transfer-inv}.

\begin{theorem}[Handlebody base case]\label{thm:handlebody}
For every connected balanced sutured handlebody $(H, \gamma)$,
\begin{equation}\label{eq:handlebody-base}
\dim_{\mathbb{C}} \SHI(H, \gamma) = \dim_{\mathbb{C}} \SFH(H, \gamma; \mathbb{C}).
\end{equation}
\end{theorem}

\begin{proof}
Apply Lemma~\ref{lem:handlebody-to-seifert} to obtain a knot $K \subset S^3$ and a compact connected oriented Seifert surface $\Sigma \subset S^3$ with $\partial \Sigma = K$ satisfying \eqref{eq:handlebody-transfer-inv}. Let $g := g(\Sigma) \ge 0$ denote the genus of $\Sigma$.

Consider the strongly balanced sutured knot exterior $S^3(K) = (S^3 \setminus \interior(N(K)),\, \gamma_\mu)$, where $\gamma_\mu$ consists of two oppositely oriented meridians of $K$. The intersection $\Sigma_K := \Sigma \cap S^3(K)$ is a properly embedded admissible surface in $S^3(K)$ with connected longitudinal boundary intersecting $\gamma_\mu$ transversely in two points ($n = \frac{1}{2}|\partial \Sigma_K \cap \gamma_\mu| = 1$) and Euler characteristic $\chi(\Sigma_K) = 1 - 2g$, so that
\[
\frac{1}{2}\bigl(n - \chi(\Sigma_K)\bigr) = g
\]
(equivalently, $c(\Sigma_K) = 2g$ in the doubled normalization of \cite[Definition~2.11 and Lemma~2.13]{BLSY26}, where grading $2s$ corresponds to the Alexander grading $s$ of \cite[Definition~2.5]{KM10a} and \cite[Theorem~2.21]{LY22}). Because any two Seifert surfaces of $K \subset S^3$ have no closed components, represent the same relative homology class in $H_2(S^3(K), \partial S^3(K); \mathbb{Z})$, and may be isotoped to coincide in a product collar of the longitudinal boundary curve on $\partial S^3(K)$ (giving zero relative rotation number, cf.\ \cite[p.~27]{Juh08}), \cite[Lemma~2.13(3)]{BLSY26} ensures that the $\Sigma_K$-grading on $\SHI(S^3(K)) = \KHI(K)$ agrees with the standard Alexander grading $\KHI(K, s)$ for every $s \in \mathbb{Z}$ (regardless of whether $\Sigma$ has minimal genus or whether $g = 0$).

Sutured manifold decomposition of $S^3(K)$ along $\Sigma_K$ produces $S^3(\Sigma)$. On the instanton side, \cite[Theorem~2.4(2)]{LY24} (see also \cite[Theorem~2.21(2)]{LY22} and \cite[Lemma~2.13(6)]{BLSY26}) yields an isomorphism of complex vector spaces
\begin{equation}\label{eq:shi-top-alex}
\SHI(S^3(\Sigma)) \cong \SHI(S^3(K), \Sigma_K, g) = \KHI(K, g).
\end{equation}
On the Heegaard Floer side, \cite[Theorem~1.5]{Juh08} (applied to the Seifert surface $\Sigma$ without any minimality assumption, stated over $\mathbb{Z}$ and hence holding over $\mathbb{C}$ by the universal coefficient theorem) gives
\begin{equation}\label{eq:sfh-top-alex}
\SFH(S^3(\Sigma); \mathbb{C}) \cong \HFKhat(S^3, K, g; \mathbb{C}).
\end{equation}
Combining \eqref{eq:handlebody-transfer-inv}, \eqref{eq:shi-top-alex}, Lemma~\ref{lem:alex-graded-knot} at $s = g$, and \eqref{eq:sfh-top-alex}, we conclude that
\begin{align*}
\dim_{\mathbb{C}} \SHI(H, \gamma)
&= \dim_{\mathbb{C}} \SHI(S^3(\Sigma))
 = \dim_{\mathbb{C}} \KHI(K, g) \\
&= \dim_{\mathbb{C}} \HFKhat(S^3, K, g; \mathbb{C})
 = \dim_{\mathbb{C}} \SFH(S^3(\Sigma); \mathbb{C})
 = \dim_{\mathbb{C}} \SFH(H, \gamma; \mathbb{C}).
\qedhere
\end{align*}
\end{proof}

\section{Vertical-Arc Drilling and the Instanton Large-Twist Limit}\label{sec:drilling}

Throughout the paper we follow the conventions of \cite[Definition~2.2]{Juh06}, \cite[\S7.4]{KM10b}, and \cite[Definition~2.1]{BLSY26}: a \emph{balanced sutured three-manifold} $(M,\gamma)$ is a nonempty compact oriented three-manifold with nonempty boundary on every component, no closed components, sutures $\gamma\subset\partial M$ meeting every component of $\partial M$, and $\chi(R_+(\gamma))=\chi(R_-(\gamma))$. As in Section~\ref{sec:intro}, we write $i(M,\gamma)$ and $h(M,\gamma)$ for the dimensions of $\SHI(M,\gamma)$ and $\SFH(M,\gamma;\mathbb{C})$ over $\mathbb{C}$.

In this section we first make $M$ connected and then remove arcs from it until a handlebody is left. At the end we prove the growth formula for $i$. It rests on an exact triangle of Li and Ye. One of its maps vanishes for large $n$, and for this the arcs have to be rationally null-homologous. This is the reason for the last statement of Lemma~\ref{lem:vertical-drilling}.

\begin{lemma}[Reduction to connected balanced sutured three-manifolds]\label{lem:connected-reduction}
Let $(M,\gamma)$ be a nonempty balanced sutured three-manifold with $c=|\pi_0(M)|\ge 1$ connected components and $H_2(M;\mathbb{Z})=0$. Attaching $c-1$ pairwise disjoint contact $1$-handles along a spanning tree of $\pi_0(M)$ yields a connected balanced sutured three-manifold $(M',\gamma')$ satisfying
\[
  H_2(M';\mathbb{Z})=0,
  \qquad
  i(M',\gamma')=i(M,\gamma),
  \qquad
  h(M',\gamma')=h(M,\gamma).
\]
\end{lemma}

\begin{proof}
Each component of $M$ has nonempty boundary meeting $\gamma$ nontrivially, so we may pick $c-1$ disjoint pairs of disks $(D_r^-,D_r^+)$ on $\partial M$, each intersecting $\gamma$ in a single properly embedded arc, whose endpoints connect the $c$ components of $M$ in a tree. Attaching a contact $1$-handle along each pair $(D_r^-,D_r^+)$ decreases both $\chi(R_+)$ and $\chi(R_-)$ by $1$ per handle, producing a connected balanced sutured three-manifold $(M',\gamma')$ whose underlying three-manifold is the boundary connected sum of the components of $M$; hence $H_2(M';\mathbb{Z})\cong H_2(M;\mathbb{Z})=0$. Conversely, $(M,\gamma)$ is obtained from $(M',\gamma')$ by decomposing along the $c-1$ pairwise disjoint cocore product disks. By \cite[Definition~3.2]{BS16b} (see also \cite[(2.8)]{BLSY26}) on the instanton side and \cite[Lemma~9.13]{Juh06} (over $\mathbb{Z}$, tensored with $\mathbb{C}$; note that if any component of $M$ is individually unbalanced, \cite[Proposition~2.9]{Juh06} gives unequal counts of attaching curves on that component, so the cut diagram and its boundary-band extension both have no generators and vanish) on the Heegaard Floer side, both complex dimensions are preserved. On the instanton side no component of $M$ needs to be balanced by itself: the bands of the $1$-handles become part of the connected auxiliary surface in the closure, so $(M,\gamma)$ and $(M',\gamma')$ have a common closure.
\end{proof}

\begin{lemma}[Boundary connectedness and vertical-arc reduction to a handlebody]\label{lem:vertical-drilling}
Let $(M,\gamma)$ be a connected balanced sutured three-manifold with $H_2(M;\mathbb{Z})=0$. Then:
\begin{enumerate}
\item $\partial M$ is connected.
\item There exists a finite disjoint collection $T=a_1\cup\dots\cup a_m$ of properly embedded vertical arcs in $(M,\gamma)$ (meaning $|a_k\cap R_+(\gamma)|=|a_k\cap R_-(\gamma)|=1$ for each $k=1,\dots,m$) such that the exterior $M_T=M\setminus\interior(N(T))$ is a handlebody.
\item For every subset $I\subseteq\{1,\dots,m\}$, the partial exterior $M_I=M\setminus\interior\bigl(N(\bigcup_{k\in I} a_k)\bigr)$ satisfies $H_2(M_I;\mathbb{Z})=0$. Moreover, for every $k\notin I$, the arc $a_k$ is rationally null-homologous in $(M_I,\partial M_I)$, i.e.\ $[a_k]=0\in H_1(M_I,\partial M_I;\mathbb{Q})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) In the homology long exact sequence of the pair $(M,\partial M)$,
\[
  0 = H_3(M;\mathbb{Z}) \longrightarrow H_3(M,\partial M;\mathbb{Z})
  \xrightarrow{\;\partial\;} H_2(\partial M;\mathbb{Z})
  \longrightarrow H_2(M;\mathbb{Z}) = 0,
\]
the connecting map $\partial\colon \mathbb{Z} \to \mathbb{Z}^{|\pi_0(\partial M)|}$ is surjective, forcing $|\pi_0(\partial M)|=1$.

(2) Since $M$ is a compact connected oriented three-manifold with nonempty boundary, it admits a handle decomposition consisting of a single $0$-handle, finitely many $1$-handles, and finitely many $2$-handles (no $3$-handles are required because $\partial M\neq\emptyset$). Let $H\subset M$ be the union of the $0$-handle and all $1$-handles; then $H$ is a handlebody, and $M$ is obtained from $H$ by attaching $m$ three-dimensional $2$-handles. The cocores $a'_1,\dots,a'_m$ of these $2$-handles are pairwise disjoint properly embedded arcs in $M$ whose exterior $M\setminus\interior(N(a'_1\cup\dots\cup a'_m))$ is diffeomorphic to $H$. Since $\partial M$ is connected by~(1) and both $\interior(R_+(\gamma))$ and $\interior(R_-(\gamma))$ are nonempty open subsets of $\partial M$ (as $\gamma$ separates $\partial M$ into $R_+(\gamma)$ and $R_-(\gamma)$), the ordered configuration space of $2m$ distinct points in $\partial M$ is path connected. Extending a path of configurations by ambient isotopy across a collar of $\partial M$ in $M$, applied solely to the arcs $a'_1,\dots,a'_m$, moves one endpoint of each $a'_k$ into $\interior(R_+(\gamma))$ and the other into $\interior(R_-(\gamma))$ (tested against the original suture $\gamma$) while keeping all $2m$ endpoints pairwise distinct. The images $a_1,\dots,a_m$ form a vertical tangle $T$ whose exterior $M_T$ is diffeomorphic to the handlebody $H$.

(3) If $I'=I\setminus\{k\}$ for some $k\in I$, then $M_{I'}$ is obtained from $M_I$ by attaching a three-dimensional $2$-handle $D^2\times[-1,1]$ along the meridian of $a_k$ on $\partial M_I$. By excision, $H_3(M_{I'},M_I;\mathbb{Z})\cong H_3(D^2,S^1;\mathbb{Z})=0$, so the long exact sequence of the pair $(M_{I'},M_I)$ gives an injection
\[
  0 = H_3(M_{I'},M_I;\mathbb{Z}) \longrightarrow H_2(M_I;\mathbb{Z})
  \longrightarrow H_2(M_{I'};\mathbb{Z}).
\]
By induction on $|I|$ starting from $M_\emptyset=M$ with $H_2(M;\mathbb{Z})=0$, we obtain $H_2(M_I;\mathbb{Z})=0$ for every $I\subseteq\{1,\dots,m\}$. Finally, by Poincar\'e--Lefschetz duality and the universal coefficient theorem,
\[
  H_1(M_I,\partial M_I;\mathbb{Q})
  \;\cong\; H^2(M_I;\mathbb{Q})
  \;\cong\; \Hom_{\mathbb{Q}}\bigl(H_2(M_I;\mathbb{Q}),\mathbb{Q}\bigr)
  = 0,
\]
so every vertical arc $a_k$ ($k\notin I$) satisfies $[a_k]=0\in H_1(M_I,\partial M_I;\mathbb{Q})$.
\end{proof}

We now recall the single-arc banded twist construction of Li and Ye \cite[\S3.1]{LY24} (originating in \cite[\S3.2]{LY22}) and check that it can be carried out away from the remaining arcs of a vertical tangle. Let $(M,\gamma)$ be a connected balanced sutured three-manifold with $H_2(M;\mathbb{Z})=0$, and let $T=a_1\cup\dots\cup a_m$ ($m\ge 1$) be a vertical tangle in $(M,\gamma)$ with handlebody exterior $M_T$. Orient $a=a_1$ from its endpoint $p_+\in\interior(R_+(\gamma))$ to its endpoint $p_-\in\interior(R_-(\gamma))$, and let $M_a=M\setminus\interior(N(a))$, with positively oriented meridian $\gamma_1\subset\partial N(a)$.

Because every component of $\partial M$ meets $\gamma$, every component of $R_+(\gamma)$ and $R_-(\gamma)$ has nonempty boundary on $\gamma$. Deleting the $m-1$ interior points $a_2\cap R_+(\gamma),\dots,a_m\cap R_+(\gamma)$ from the two-manifold $R_+(\gamma)$ preserves connectedness of each component, so we may choose embedded arcs $\zeta_+\subset R_+(\gamma)$ (joining $p_+$ to $\gamma$) and $\zeta_-\subset R_-(\gamma)$ (joining $p_-$ to $\gamma$) with distinct endpoints on $\gamma$ and disjoint from $a_2,\dots,a_m$. After removing $\interior(N(a))$ and extending across $\partial N(a)$ along two disjoint arcs parallel to $a$ with distinct endpoints on $\gamma_1$, these become disjoint properly embedded arcs in $R_\pm(\gamma\cup\gamma_1)$ joining $\gamma_1$ to $\gamma$. Following \cite[\S3.1, Fig.~7]{LY24} (see Figure~\ref{fig:drilling}), let $\Gamma_0$ be obtained from $\gamma\cup\gamma_1$ by band sum along $\zeta_+$ and $\zeta_-$, and for each $n\in\mathbb{N}$ let $\Gamma_n$ be obtained from $\Gamma_0$ by $n$ twists along $-\gamma_1$ inside a narrow collar neighborhood of $\gamma_1$ on $\partial N(a)$.

We state the growth formula for $(-M,-\gamma)$, as in \cite{LY24}. In Section~\ref{sec:main-proof} we apply it to the manifold with the reversed orientation. This also reverses the direction of the twists, and for this reason Theorem~\ref{thm:sfh-slope} allows both directions.

\begin{lemma}[Preservation of hypotheses and the instanton large-twist limit]\label{lem:shi-slope}
In the setting above, for every $n\in\mathbb{N}$:
\begin{enumerate}
\item $(M_a,\Gamma_n)$ is a connected balanced sutured three-manifold with $H_2(M_a;\mathbb{Z})=0$, and $T'=a_2\cup\dots\cup a_m$ is a vertical tangle of $m-1$ arcs in $(M_a,\Gamma_n)$ whose exterior is the handlebody $M_T$.
\item There exists $n_0\in\mathbb{N}$ such that for all $n\ge n_0$,
\[
  i(-M_a,-\Gamma_{n+1}) - i(-M_a,-\Gamma_n) = i(-M,-\gamma),
\]
and hence
\[
  \lim_{n\to+\infty}\frac{i(-M_a,-\Gamma_n)}{n} = i(-M,-\gamma).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Removing the open tubular neighborhood $\interior(N(a))$ of a single vertical arc leaves $M_a$ connected, and Lemma~\ref{lem:vertical-drilling}(3) gives $H_2(M_a;\mathbb{Z})=0$. On $\partial M_a$, drilling $a$ removes a disk from each of $R_+(\gamma)$ and $R_-(\gamma)$ and adds an annulus to each, preserving $\chi(R_+)=\chi(R_-)$ for $\gamma\cup\gamma_1$. The two band sums along $\zeta_+$ and $\zeta_-$ together preserve balance: each of $R_+(\gamma\cup\gamma_1)$ and $R_-(\gamma\cup\gamma_1)$ is slit along one arc (adding $1$ to its Euler characteristic) and receives a band from the opposite region (subtracting $1$ from its Euler characteristic), so its Euler characteristic is unchanged. Dehn twisting along $-\gamma_1$ preserves balance and nonemptiness of the sutures for every $n\in\mathbb{N}$. Since $N(a)$, the band neighborhoods of $\zeta_\pm$, and the twist collar on $\partial N(a)$ are all disjoint from $a_2,\dots,a_m$, each arc $a_k$ ($k\ge 2$) retains exactly one endpoint in $R_+(\Gamma_n)$ and one in $R_-(\Gamma_n)$, with exterior $(M_a)_{T'}=M_T$.

(2) By Lemma~\ref{lem:vertical-drilling}(3), the vertical arc $a$ is rationally null-homologous in $(M,\partial M)$. Applying \cite[Lemmas~3.6 and~3.8]{LY24} (whose proofs are given in \cite[Lemmas~3.21 and~3.22]{LY22}, with the removal of the auxiliary trivial tangle explained in \cite[Remark~3.1]{LY24}; cf.\ also the proof of \cite[Proposition~16.5, (16.6)]{Jia26}) to the one-component vertical tangle $\{a\}$ in $(M,\gamma)$, we obtain for every $n\in\mathbb{N}$ an exact triangle of finite-dimensional complex vector spaces
\[
  \SHI(-M_a,-\Gamma_n)
  \longrightarrow \SHI(-M_a,-\Gamma_{n+1})
  \xrightarrow{\;F_{n+1}\;} \SHI(-M,-\gamma)
  \xrightarrow{\;G_n\;} \SHI(-M_a,-\Gamma_n),
\]
together with an integer $n_0\in\mathbb{N}$ such that $G_n=0$ for all $n\ge n_0$. Consequently, for every $n\ge n_0$ we have a short exact sequence
\[
  0 \longrightarrow \SHI(-M_a,-\Gamma_n)
  \longrightarrow \SHI(-M_a,-\Gamma_{n+1})
  \xrightarrow{\;F_{n+1}\;} \SHI(-M,-\gamma)
  \longrightarrow 0,
\]
whence $i(-M_a,-\Gamma_{n+1})-i(-M_a,-\Gamma_n)=i(-M,-\gamma)$. Telescoping from $n_0$ to $n$ gives $i(-M_a,-\Gamma_n)=(n-n_0)i(-M,-\gamma)+i(-M_a,-\Gamma_{n_0})$ for all $n\ge n_0$, and dividing by $n$ yields the stated limit.
\end{proof}

\section{The Large-Twist Limit for Signed Sutured Floer Homology}\label{sec:winding}

We now prove the growth formula for $h$. Twisting the sutures is a form of surgery: the manifolds $(M_a,\Gamma_n)$ arise by surgery on one knot $J$, and only the slope of the surgery depends on $n$. In a Heegaard diagram this means that one curve $\lambda_n$ winds $n$ times around a fixed curve $\mu$ (Figure~\ref{fig:winding}). The old complex, which computes $h(M,\gamma)$, uses $\mu$, and the new one, which computes $h(M_a,\Gamma_n)$, uses $\lambda_n$. So each old generator has $n$ lifts among the new ones. We show that, up to $O(1)$ generators, the new complex is a direct sum of pieces, $n-O(1)$ of them for each summand of the old complex. The generators of each piece correspond to those of its old summand, and we prove that the piece also has the same homology.

We use only how fast the ranks grow, so we may discard boundedly many generators and work with the signed triangle product on one diagram at a time.

\begin{theorem}[Signed sutured Floer large-twist limit]\label{thm:sfh-slope}
Let $(M,\gamma)$ be a nonempty balanced sutured three-manifold with $H_2(M;\mathbb{Z})=0$. Let $a$ be a vertical arc and let $(M_a,\Gamma_n)$ be the banded, twisted sutured manifolds of \cite[\S3.1]{LY24} for this single arc, allowing either choice of direction for all $n$ twists from $\Gamma_0$. Then, as $n\to+\infty$,
\[
  h(M_a,\Gamma_n) = n\,h(M,\gamma) + O(1).
\]
The implied constant can depend on the pair, the arc, and the two bands.
\end{theorem}

The proof takes the rest of this section. We first find the knot $J$, then set up a Heegaard triple, and then count the pieces, which we call copies. Finally we compare each copy with its old summand by a triangle map, whose matrix is triangular with diagonal entries $\pm1$. The signs and the analysis behind this map are in Appendix~\ref{app:triangle}.

\subsection{The dual knot}

We may assume $M$ is connected. Indeed, join the components of $M$ in a spanning tree by contact $1$-handles using suture intervals away from the bands and twist collar; these attachments commute with drilling and twisting for all $n$, preserve $H_2=0$, and preserve both ranks in the formula by Lemma~\ref{lem:connected-reduction} (using \cite[Lemma~9.13]{Juh06}). This also handles pairs balanced only in the aggregate.

Let $c$ be the meridian of the drilled arc on $\partial M_a$. After banding, $c$ meets $\Gamma_0$ twice. Push $c$ slightly inside, and on the boundary of its tubular neighborhood denote the meridian by $m$ and the surface parallel by $l$. Filling along $l$ gives a sutured manifold $(N,\delta)$ obtained from $(M,\gamma)$ by a contact $1$-handle. Indeed, the surface-framed surgery amounts to a contact $2$-handle along $c$ followed by a contact $1$-handle \cite[\S3.3, Figs.~3--4, (10)]{BS16b}. Compression along $c$ caps the two sides of the drilled tube and undoes the two bands, restoring the original sutures \cite[proof of Lemma~3.6]{LY24}. Hence
\[
  H_2(N;\mathbb{Z})=0,\qquad h(N,\delta)=h(M,\gamma).
\]
For the second equality use the product disk of the $1$-handle \cite[Lemma~9.13]{Juh06}; its diagrammatic proof works with signs over $\mathbb{Z}$ as the added band is disjoint from all disk domains.

Let $J$ be the core of the $l$-filling. The parallelism annulus from $c$ to $l$ caps with a meridian disk of the attached solid torus to give a properly embedded disk in $N$ meeting $J$ once. In particular, $[J]$ has infinite order in $H_1(N;\mathbb{Z})$. In the exterior of $J$, take $\mu=l$ as meridian and $\lambda=m$ (up to sign) as longitude. The pairs $(M_a,\Gamma_n)$ are Dehn fillings of the exterior of $J$ with slopes $\lambda+\epsilon n\mu$ for one fixed $\epsilon\in\{1,-1\}$ (determined by the twist direction). To see this, twist the parallelism annulus in the exterior: its boundary action twists the sutures once along $c$ and takes $m$ to $m\pm l$ on the inner torus. Iterating gives the assertion; in particular, there is one full winding per twist of the sutures.

\subsection{The triple and its periods}

Use a sutured Heegaard triple subordinate to the framed knot $J$ \cite[Definitions~6.2--6.4, Lemma~6.5, and Proposition~6.6]{Juh16}. Performing exterior stabilizations if necessary \cite[Definition~6.4 and Lemma~6.5]{Juh16}, we arrange that the connected Heegaard surface $\Sigma$ has $d\ge 3$ curves in each attaching set:
\[
  \boldsymbol\alpha,\qquad
  \boldsymbol\beta=(\boldsymbol\beta',\mu),\qquad
  \boldsymbol\eta=(\boldsymbol\eta',\lambda_n),
\]
with $n\ge 2$. Here and below curves are also used for their homology classes. The old pair $(\Sigma,\boldsymbol\alpha,\boldsymbol\beta)$ presents $(N,\delta)$, the new pair $(\Sigma,\boldsymbol\alpha,\boldsymbol\eta)$ presents $(M_a,\Gamma_n)$, and $\lambda_n$ is obtained by winding a fixed longitude $\lambda$ around $\mu$ through $n$ turns of sign $\epsilon$. The curves $\mu,\lambda$ intersect once transversely and miss $\boldsymbol\beta'$. Under compression along $\boldsymbol\beta'$ they lie on the punctured torus of the knot exterior, so the image of $\lambda$ in $H_1(N;\mathbb{Z})$ is $\pm[J]$. The curves $\boldsymbol\eta'$ are small Hamiltonian translates of the corresponding $\boldsymbol\beta'$ curves, one in each of a collection of pairwise disjoint annuli, with two transverse intersections per pair. Use a separate annulus $A$ around $\mu$ for the winding. Across all these annuli the $\boldsymbol\alpha$ curves consist of radial strands. We choose the translates small enough that each strand meets the corresponding translate just once, away from the two intersections of the pair.

Put
\[
  F = H_1(\Sigma;\mathbb{Z})/\langle\boldsymbol\alpha,\boldsymbol\beta'\rangle.
\]
The classes of the old attaching curves $\boldsymbol\alpha\cup\boldsymbol\beta$ together are independent over $\mathbb{Z}$. Indeed, $N$ has the homotopy type of $\Sigma$ with one $2$-cell attached along each curve of $\boldsymbol\alpha\cup\boldsymbol\beta$, and the kernel of the boundary map from the free abelian group on these $2$-cells to $H_1(\Sigma;\mathbb{Z})$ is $H_2(N;\mathbb{Z})=0$. Thus $\mu$ has infinite order in $F$. Since $F/\langle\mu\rangle=H_1(N;\mathbb{Z})$, the proper disk meeting $J$ once shows that $\mu$ and $\lambda$ are linearly independent in $F$. Consequently, even over $\mathbb{Q}$, the only homological relations among all three attaching sets are linear combinations of the differences of corresponding translates $\beta'_j-\eta'_j$. In particular, neither the old pair nor the new pair has a nonzero periodic domain.

A triply periodic domain is therefore a linear combination of the thin annular domains between corresponding translates $\beta'_j$ and $\eta'_j$. Its boundary determines it uniquely since $\Sigma$ has no closed component. In each translated annulus the two curves bound two bigons, which we call lobes, and the thin domain has opposite signs on them. Because the annuli are pairwise disjoint, every nonzero such linear combination has both positive and negative multiplicities. This proves admissibility of the full triple \cite[Definition~5.10]{Juh16}.

\subsection{Copies of the old classes}\label{subsec:copies}

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize,
  pt/.style={circle,draw=black,fill=black,inner sep=0pt,minimum size=3.6pt},
  newpt/.style={circle,draw=greenpr,fill=greenpr,inner sep=0pt,minimum size=4.6pt}]
\begin{scope}[x=6.2cm,y=3.3cm,yshift=5.0cm]
  \node[anchor=west,font=\small\bfseries] at (-0.02,1.26) {(a) The annulus $A$ for $n=5$};
  \node[anchor=south,inner sep=2pt] at (0.6,1) {$\alpha$};
  \node[anchor=south,inner sep=2pt] at (0.3,1) {$\lambda_n$};
  \node[anchor=east,inner sep=3pt] at (0,0.4) {$\mu$};
  \draw[black!55,dashed] (0,0) -- (0,1) (1,0) -- (1,1);
  \draw[black!80] (0,0) -- (1,0) (0,1) -- (1,1);
  \draw[amberacc,line width=1.1pt] (0.6,0) -- (0.6,1);
  \draw[blueacc,line width=1.1pt] (0,0.4) -- (1,0.4);
  \draw[greenpr,line width=1.1pt] (0.3,0) -- (1,0.14) (0,0.14) -- (1,0.34) (0,0.34) -- (1,0.54)
     (0,0.54) -- (1,0.74) (0,0.74) -- (1,0.94) (0,0.94) -- (0.3,1);
  \foreach \i in {0,...,4} {\node[newpt] at (0.6,0.06+0.2*\i) {};}
  \foreach \i in {1,3,4} {\node[anchor=north west,inner sep=2pt] at (0.605,0.055+0.2*\i) {$x_\i$};}
  \node[anchor=south east,inner sep=2.5pt] at (0.597,0.075) {$x_0$};
  \node[anchor=south east,inner sep=2pt] at (0.597,0.47) {$x_2$};
  \node[pt] at (0.6,0.4) {};
  \node[anchor=north east,inner sep=2pt] at (0.597,0.395) {$x$};
  \node[pt] at (0.3,0.4) {};
  \node[anchor=north,inner sep=3pt] at (0.3,0.4) {$\Theta$};
  \node[anchor=west,align=left] at (1.08,0.86) {\textcolor{greenpr}{$\lambda_n$} winds $n$ times around $A$};
  \node[anchor=west,align=left] at (1.08,0.64) {\textcolor{amberacc}{$\alpha$} is a radial strand};
  \node[anchor=west,align=left] at (1.08,0.40) {\textcolor{blueacc}{$\mu$} is the core of $A$};
  \node[anchor=west,align=left] at (1.08,0.13) {the old point $x\in\alpha\cap\mu$ has the $n$ lifts\\$x_0,\dots,x_{n-1}\in\alpha\cap\lambda_n$};
\end{scope}
\begin{scope}[x=2.35cm,y=3.3cm]
  \node[anchor=west,font=\small\bfseries] at (-0.05,1.26) {(b) The covering strip of $A$};
  \foreach \k in {0,...,4} {\node[anchor=south,inner sep=2pt] at (0.6+\k,1) {$\alpha$};}
  \node[anchor=south,inner sep=2pt] at (5.3,1) {$\lambda_n$};
  \node[anchor=east,inner sep=3pt] at (0,0.4) {$\mu$};
  \fill[blueacc!18] (2.3,0.4) -- (4.6,0.4) -- (4.6,0.86) -- cycle;
  \fill[blueacc!18] (2.3,0.4) -- (0.6,0.4) -- (0.6,0.06) -- cycle;
  \node[anchor=north west,inner sep=2pt] at (1.61,0.255) {$x_1$};
  \node[anchor=south west,inner sep=2pt] at (2.61,0.5) {$x_2$};
  \node[anchor=south east,inner sep=2pt] at (3.59,0.67) {$x_3$};
  \draw[black!80] (0,0) -- (5.6,0) (0,1) -- (5.6,1);
  \foreach \k in {0,...,4} {\draw[amberacc,line width=0.9pt] (0.6+\k,0) -- (0.6+\k,1);}
  \draw[blueacc,line width=1.1pt] (0,0.4) -- (5.6,0.4);
  \draw[greenpr,line width=1.2pt] (0.3,0) -- (5.3,1);
  \foreach \i in {0,...,4} {\node[newpt] at (0.6+\i,0.06+0.2*\i) {};\node[pt] at (0.6+\i,0.4) {};}
  \node[anchor=north west,inner sep=2pt] at (4.61,0.85) {$x_4$};
  \node[anchor=east,inner sep=4pt] at (0.6,0.085) {$x_0$};
  \node[anchor=north west,inner sep=2pt] at (4.61,0.39) {$x$};
  \node[anchor=south west,inner sep=2pt] at (0.61,0.41) {$x$};
  \node[pt] at (2.3,0.4) {};
  \node[anchor=south,inner sep=4pt] at (2.3,0.4) {$\Theta$};
\end{scope}
\end{tikzpicture}
\caption{The winding region, drawn for $n=5$. In $A$, the point $\Theta$ is the only intersection of $\mu$ and $\lambda_n$. (a)~The left and right sides are identified. (b)~In the covering strip the winding curve becomes a straight line. The shaded triangles with corners $x$, $\Theta$, and $x_i$, shown for $i=0$ and $i=4$, are the parts in $A$ of the triangles that give the diagonal entries $\pm1$.}
\label{fig:winding}
\end{figure}

The curve $\lambda_n$ consists of a helical arc inside $A$, which does the winding, and of a returning arc outside $A$. Model $A$ on $(\mathbb{R}/\mathbb{Z})\times[0,1]$ with $\mu$ horizontal. Inside $A$ use the helical arc $(\theta_*+\epsilon nt,t)$, $0\le t\le 1$, for $\lambda_n$ ($n\ge 2$), and keep the returning arc outside $A$ fixed. Choose $\theta_*$ off the radial strands and place $\mu$ at an interior level where the angle is $\theta_*$, for example after $\lfloor n/2\rfloor$ turns; this amounts to changing the transverse coordinate in $A$. Smooth at the ends away from all intersections. Each old generator $x\in\mathbb{T}_{\boldsymbol\alpha}\cap\mathbb{T}_{\boldsymbol\beta}$ now has $n$ winding lifts $x_i$ ($0\le i<n$), obtained by taking the intersection in turn $i$ on its radial strand in $A$ and taking the nearest translated intersections in the other annuli (Figure~\ref{fig:winding}(a)). Only a bounded number of new generators use the returning arc of $\lambda_n$ outside $A$, since that arc and all other curves outside $A$ are fixed independently of $n$. (If the old diagram has no generators at all, then every new generator is an outside generator, giving $h(M_a,\Gamma_n)=O(1)=n\cdot 0+O(1)$ immediately.)

The relative $\Spinc$ difference class of two new generators is represented by joining their points along the attaching curves of the two sets, modulo the classes of those curves \cite[Lemma~4.7]{Juh06}. For winding generators, with a consistent direction of comparison, it takes the form
\begin{equation}\label{eq:winding-difference}
  d(x,y) + \epsilon(i-j)\mu
  \quad\text{in } F/\langle\lambda+\epsilon n\mu\rangle.
\end{equation}
Here $d(x,y)\in F$ is independent of $n,i,j$. Indeed, use the segment of the helix within $A$ and retract it to $\mu$, moving the endpoints along their radial strands. The two partial turns determine a fixed path on $\mu$, and the remaining signed whole turns give the second term. Retracting the other translated arcs changes their endpoints along the corresponding radial strands as well. This computes the difference already in $F$ for the specified choice of the helix segment; in particular, $d(x,y)$ reduces to the old difference modulo $\mu$. The classes $d(x,y)$ are additive by concatenation, since the helix segments join in an interval and all other path choices differ by curves killed in $F$.

Fix an old relative $\Spinc$ class of generators. Relative to a reference generator in it we obtain integers $b_x$ such that $d(x,y)=(b_x-b_y)\mu$. They exist integrally because the quotient giving the old difference is by the cyclic subgroup generated by $\mu$. Thus each common value of $i+\epsilon b_x$ gives a copy of the old class, provided all indices $i$ lie in $[0,n-1]$.

To exclude extra identifications, take a rational linear functional on $F\otimes\mathbb{Q}$ sending $\lambda$ to $1$ and $\mu$ to $0$. If \eqref{eq:winding-difference} vanishes, the multiple $q\in\mathbb{Z}$ of $\lambda+\epsilon n\mu$ on the right before quotienting is determined by $d(x,y)$. A second functional sending $\mu$ to $1$ and $\lambda$ to $0$ gives $i-j=qn+O(1)$, with a bound uniform over the finitely many old generators. If $i$ stays a sufficiently large fixed distance from both ends $0$ and $n-1$, this forces $q=0$. Reduction modulo $\mu$ then identifies the old classes, and the shifted indices agree. Discarding bounded end ranges (including a uniform buffer for the range of $b_x$) leaves $n-O(1)$ full copies of each old class. Remove also any copy containing an outside generator in its new relative $\Spinc$ class; since there are only $O(1)$ outside generators, this removes only boundedly many copies. Each remaining copy is a full direct summand of the new chain complex, and the total number of unused generators is $O(1)$.

\subsection{The signed triangle map}

We compare a remaining copy with its old summand by counting holomorphic triangles. One corner of these triangles is an auxiliary point $\Theta\in\mathbb{T}_{\boldsymbol\beta}\cap\mathbb{T}_{\boldsymbol\eta}$. It consists of the only intersection of $\mu$ and $\lambda_n$ and, for each $j$, of one of the two intersections of $\beta'_j$ and $\eta'_j$. Which of the two we take, and how we order $\boldsymbol\beta$ and $\boldsymbol\eta$, is fixed in Subsection~\ref{subsec:triangularity}.

\begin{proposition}[The signed triangle map]\label{prop:triangle-map}
Let $n\ge2$. Give every attaching circle an orientation and its Lie group Spin structure, and give the attaching tori $\mathbb{T}_{\boldsymbol\alpha},\mathbb{T}_{\boldsymbol\beta},\mathbb{T}_{\boldsymbol\eta}$ the product orientations and product Spin structures.
\begin{enumerate}
\item With the resulting signs, the complexes of $(\Sigma,\boldsymbol\alpha,\boldsymbol\beta)$ and $(\Sigma,\boldsymbol\alpha,\boldsymbol\eta)$ have complex homology of dimension $h(N,\delta)$ and $h(M_a,\Gamma_n)$, respectively.
\item Take generic perturbations as in Subsection~\ref{subsec:chain-map}, sufficiently close to a split complex structure, that is, one induced on the symmetric product by a complex structure on $\Sigma$. Then every holomorphic triangle has a nonnegative domain, and the signed count of holomorphic triangles with one corner at $\Theta$ is a chain map over $\mathbb{Z}$ between each remaining copy and its old summand. Its direction depends only on the sign $\epsilon$ of the winding.
\item For every triangle between these two summands with one corner at $\Theta$, the coefficient of its boundary on the returning arc of $\lambda_n$ is zero.
\end{enumerate}
\end{proposition}

The proof is in Appendix~\ref{app:triangle}. There we also use the condition $d\ge3$, which excludes bubbles.

\subsection{Triangularity and the diagonal}\label{subsec:triangularity}

We show that the matrix of the triangle map is triangular, and then we find its diagonal entries. Collapse the thin annuli onto their old cores, including $A$ onto $\mu$. In terms of domains, read off the coefficients on the old regions outside the collars; in doing so erase the returning arc, across which there is no jump by Proposition~\ref{prop:triangle-map}(3). Each old cut region with the collars removed is connected, since one has just removed narrow collars of its sides in the radial charts. The result is a domain on the old pair $(\Sigma,\boldsymbol\alpha,\boldsymbol\beta)$ between the old generators, replacing a winding lift by its old generator. Indeed, summing the changes of the boundary coefficient along a radial $\boldsymbol\alpha$ segment gives the old corner equation, while the corners of $\Theta$ involve no $\boldsymbol\alpha$ curve. A holomorphic triangle therefore gives a nonnegative old domain (Proposition~\ref{prop:triangle-map}(2)). Such domains define a partial order in the direction of the map, since they add and no nonzero nonnegative periodic domain exists. Equivalently, one can order by the area of the old domain from a fixed reference generator, choosing the sign so that a nonzero nonnegative domain strictly increases area. This defines a filtration because the old domain is unique. Thus the matrix of the chain map is triangular.

A diagonal triangle projects to the zero old domain. Its domain is therefore supported in the disjoint annuli, with one point in each annulus at every corner (giving three vertices of the coordinate triangle in each annulus). We describe the domain and its split holomorphic representative in local coordinates, as in \cite[proof of Theorem~4.1, pp.~23--24]{OS04} and \cite[Definition~4.3 and Fig.~1]{OS11}. In the universal covering strip of $A$, the three sides lie on a horizontal line, a vertical line, and the straight lift of the helix. Take the lift ending at the chosen winding point and follow the helix back to its intersection with the core $\mu$; the three segments bound a Euclidean triangle (Figure~\ref{fig:winding}(b)). Its cyclic side order depends only on the sign $\epsilon$ of the slope, since switching the side of the horizontal line rotates the triangle by $\pi$ up to scaling; this determines the ordering of $\boldsymbol\beta$ and $\boldsymbol\eta$ above. The zero returning coefficient (Proposition~\ref{prop:triangle-map}(3)) fixes the lifted helical path up to homotopy, and the radial path stays in its strand, so the horizontal side has a unique lift closing the triangle. Thus the triangle is embedded upstairs even when its projection winds several times.

In each other annulus take the short triangle bounded by the radial strand, the core $\beta'_j$, and its translate $\eta'_j$. Place both intersections of the two circles in a single gap between radial strands, leaving all strands in one lobe, with the two lobes of equal area and opposite signs in the thin period (achievable with a zero-mean graph by making the long lobe shallow). Of the two ends of this lobe, choose the one giving the prescribed cyclic side order; all radial strands in the lobe give the same choice, independently of the generator. The small triangle occupies only a proper part of its lobe, so adding any nonzero multiple of the two-lobe period forces a negative coefficient either in the other lobe or in the unused part of this one. Thus each diagonal entry admits a unique nonnegative domain $D_{\mathrm{diag}}$, equal to the sum of the projection of the lifted Euclidean triangle in $A$ and one proper sub-lobe triangle in each translated annulus.

\begin{proposition}[The diagonal entries]\label{prop:diagonal}
Let $n\ge2$. For the perturbations of Proposition~\ref{prop:triangle-map}, if they are sufficiently close to the split structure, each of the finitely many domains $D_{\mathrm{diag}}$ contains exactly one holomorphic triangle, and it counts with sign $\pm1$.
\end{proposition}

For the split structure this triangle is given by the coordinate triangles that we have just described. In Subsection~\ref{subsec:diagonal-count} we show that it persists for generic nearby data, and that no other triangle appears in the same domain.

\begin{proof}[Proof of Theorem~\ref{thm:sfh-slope}]
Let $n\ge2$, and take a perturbation that is close enough to the split structure for Propositions~\ref{prop:triangle-map} and~\ref{prop:diagonal}. The triangle map is a chain map between each remaining copy and its old summand. We have seen that its matrix is triangular, and by Proposition~\ref{prop:diagonal} its diagonal entries are $\pm1$. So it is invertible over $\mathbb{Z}$ and over $\mathbb{C}$, and each remaining copy has the same complex homology dimension as its old summand. By Subsection~\ref{subsec:copies} there are $n-O(1)$ copies of each old summand. So by Proposition~\ref{prop:triangle-map}(1) the copies contribute $n\,h(N,\delta)+O(1)$ to $h(M_a,\Gamma_n)$. The unused summands have $O(1)$ generators in total. This yields $h(M_a,\Gamma_n) = n\,h(N,\delta) + O(1) = n\,h(M,\gamma) + O(1)$.
\end{proof}

\section{Proof of the Main Theorems}\label{sec:main-proof}

We now combine Theorem~\ref{thm:handlebody}, Lemma~\ref{lem:shi-slope}, and Theorem~\ref{thm:sfh-slope} to prove Theorem~\ref{thm:main-sutured}. Theorems~\ref{thm:qhs3} and~\ref{thm:knots} then follow.

\begin{proof}[Proof of Theorem~\ref{thm:main-sutured}]
By Lemma~\ref{lem:connected-reduction}, attaching $|\pi_0(M)|-1$ contact $1$-handles along a spanning tree of the components of $M$ preserves $H_2=0$ and both complex dimensions $i$ and $h$, so we may assume without loss of generality that $M$ is connected.

For each integer $m\ge 0$, consider the statement $\mathcal{P}(m)$: for every connected balanced sutured three-manifold $(M,\gamma)$ with $H_2(M;\mathbb{Z})=0$ that admits a vertical tangle $T=a_1\cup\dots\cup a_m$ of $m$ arcs whose exterior $M_T$ is a handlebody, we have $i(M,\gamma)=h(M,\gamma)$.

By Lemma~\ref{lem:vertical-drilling}(2), every connected balanced sutured three-manifold $(M,\gamma)$ with $H_2(M;\mathbb{Z})=0$ satisfies the hypothesis of $\mathcal{P}(m)$ for some $m\ge 0$, so it suffices to prove $\mathcal{P}(m)$ for all $m\ge 0$ by induction on $m$.

\emph{Base case $m=0$.} When $m=0$, $M=M_\emptyset$ is itself a connected handlebody, so $i(M,\gamma)=h(M,\gamma)$ holds by Theorem~\ref{thm:handlebody}.

\emph{Inductive step.} Suppose $m\ge 1$ and $\mathcal{P}(m-1)$ holds. Let $(M,\gamma)$ be a connected balanced sutured three-manifold with $H_2(M;\mathbb{Z})=0$ admitting an $m$-component vertical tangle $T=a_1\cup\dots\cup a_m$ with handlebody exterior $M_T$. Simultaneous orientation reversal sends $(M,\gamma)$ to the connected balanced sutured three-manifold $(M',\gamma'):=(-M,-\gamma)$, which still satisfies $H_2(M';\mathbb{Z})=0$, preserves the underlying subsurfaces $R_+(\gamma')=-R_+(\gamma)$ and $R_-(\gamma')=-R_-(\gamma)$, and retains the same arcs $T$ (oriented from $R_+$ to $R_-$) as an $m$-component vertical tangle with handlebody exterior.

Applying the construction of Section~\ref{sec:drilling} to $(M',\gamma')$ and $a=a_1$ yields the banded, twisted family $(M'_a,\Gamma'_n)$ ($n\in\mathbb{N}$). Reversing orientations back produces the family
\[
  (M_a,\widetilde\Gamma_n) := (-M'_a,-\Gamma'_n),
\]
where $M_a=M\setminus\interior(N(a))$ and $\widetilde\Gamma_n$ is obtained from $\gamma\cup\gamma_1$ by band sums along the arcs $\zeta_\pm$ (disjoint from $a_2,\dots,a_m$) followed by $n$ twists along the meridian of $a$ in the opposite handedness to that of $(M'_a,\Gamma'_n)$ (since reversing the orientation of the boundary surface $\partial M_a$ reverses the handedness of a Dehn twist, while also flipping the sign of the oriented meridian for the band data).

By Lemma~\ref{lem:shi-slope}(1) applied to $(M',\gamma')$ (and then reversing orientations), for every $n\in\mathbb{N}$ the pair $(M_a,\widetilde\Gamma_n)$ is a connected balanced sutured three-manifold with $H_2(M_a;\mathbb{Z})=0$ admitting the $(m-1)$-component vertical tangle $T'=a_2\cup\dots\cup a_m$ with handlebody exterior $M_T$. Hence the induction hypothesis $\mathcal{P}(m-1)$ gives
\begin{equation}\label{eq:ind-equality}
  i(M_a,\widetilde\Gamma_n) = h(M_a,\widetilde\Gamma_n)
  \qquad\text{for all } n\in\mathbb{N}.
\end{equation}
On the instanton side, Lemma~\ref{lem:shi-slope}(2) applied to $(M',\gamma')$ (using $-M'=M$ and $-\gamma'=\gamma$) yields
\begin{equation}\label{eq:shi-lim}
  \lim_{n\to+\infty}\frac{i(M_a,\widetilde\Gamma_n)}{n} = i(M,\gamma).
\end{equation}
On the Heegaard Floer side, Theorem~\ref{thm:sfh-slope} applied directly to $(M,\gamma)$ and the twisted family $(M_a,\widetilde\Gamma_n)$ gives
\begin{equation}\label{eq:sfh-lim}
  \lim_{n\to+\infty}\frac{h(M_a,\widetilde\Gamma_n)}{n} = h(M,\gamma).
\end{equation}
Combining \eqref{eq:ind-equality}, \eqref{eq:shi-lim}, and \eqref{eq:sfh-lim} yields $i(M,\gamma)=h(M,\gamma)$, completing the induction. Since $\SHI(M,\gamma)$ and $\SFH(M,\gamma;\mathbb{C})$ are finite-dimensional complex vector spaces of equal dimension, they are noncanonically isomorphic. Finally, in the spectral sequence of \cite[Corollary~1.2]{Jia26}, every nonzero higher differential strictly lowers total complex dimension, so equality of dimensions forces $E^2=E^\infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:qhs3}]
Let $Y(1)=(Y\setminus\interior(B^3),\delta)$ be the balanced sutured three-manifold obtained by removing an open $3$-ball from $Y$ and placing a single simple closed suture on $\partial B^3$ \cite[Example~2.3]{Juh06}. By excision, Poincar\'e duality, and the universal coefficient theorem,
\[
  H_2(Y\setminus\interior(B^3);\mathbb{Z})
  \;\cong\; H_2(Y;\mathbb{Z})
  \;\cong\; H^1(Y;\mathbb{Z})
  \;\cong\; \Hom_{\mathbb{Z}}(H_1(Y;\mathbb{Z}),\mathbb{Z})
  = 0,
\]
because $H_1(Y;\mathbb{Z})$ is finite. By \cite[Definition~2.17]{LY22} (using \cite[\S7.4]{KM10b}), $I^\#(Y;\mathbb{C})\cong\SHI(Y(1))$, while by \cite[Proposition~9.1]{Juh06} (and \cite[\S7.2]{AM25} with signs over $\mathbb{Z}$), $\HFhat(Y;\mathbb{C})\cong\SFH(Y(1);\mathbb{C})$. Theorem~\ref{thm:main-sutured} therefore yields $I^\#(Y;\mathbb{C})\cong\HFhat(Y;\mathbb{C})$. The L-space equivalence follows immediately from equality of complex dimensions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:knots}]
Let $Y(K)=(Y\setminus\interior(N(K)),\gamma)$ be the knot complement equipped with two oppositely oriented meridional sutures on $\partial N(K)$ \cite[Example~2.4]{Juh06}. By Poincar\'e--Lefschetz duality and the universal coefficient theorem,
\[
  H_2(Y\setminus\interior(N(K));\mathbb{Z})
  \;\cong\; H^1(Y,K;\mathbb{Z})
  \;\cong\; \Hom_{\mathbb{Z}}(H_1(Y,K;\mathbb{Z}),\mathbb{Z})
  = 0,
\]
since the exact sequence $H_1(Y;\mathbb{Z})\to H_1(Y,K;\mathbb{Z})\to\widetilde{H}_0(K;\mathbb{Z})=0$ shows that $H_1(Y,K;\mathbb{Z})$ is a quotient of the finite group $H_1(Y;\mathbb{Z})$ and hence finite. By \cite[Definition~7.13]{KM10b}, $\KHI(Y,K)=\SHI(Y(K))$, while by \cite[Proposition~9.2]{Juh06} (and \cite[\S7.3]{AM25} with signs over $\mathbb{Z}$), $\HFKhat(Y,K;\mathbb{C})\cong\SFH(Y(K);\mathbb{C})$. Theorem~\ref{thm:main-sutured} now yields the claimed isomorphism.
\end{proof}

\section{Discussion}\label{sec:discussion}

Theorem~\ref{thm:main-sutured} proves the conjecture of Kronheimer and Mrowka when $H_2(M;\mathbb{Z})=0$. The isomorphisms are noncanonical, and they compare complex vector spaces only. We do not identify cobordism maps, module structures, or the torsion in integral Heegaard Floer homology. We first explain why the method stops at $H_2(M;\mathbb{Z})=0$ and then list some open problems.

\subsection*{The hypothesis on the second homology}
Three difficulties appear when $H_2(M;\mathbb{Z})$ is not zero.
\begin{enumerate}
\item \emph{Handles do not remove second homology.} Attaching a $1$-handle to the boundary of $M$ does not change $H_2(M;\mathbb{Z})$. For example, if we join the two boundary spheres of $S^2\times I$ by a $1$-handle, we obtain a punctured $S^1\times S^2$, and both manifolds have second homology $\mathbb{Z}$. So we cannot reach the case $H_2=0$ in this way. In particular, this does not help for a link $L$ with several components in a rational homology three-sphere, since the second homology of its exterior is $\mathbb{Z}^{|L|-1}$.
\item \emph{The growth formulas can fail.} Suppose that a closed oriented surface in $M$ meets the arc $a$ transversely in exactly one point. The rest of this surface lies in $M_a$, and its boundary is the meridian of $a$. So this meridian is null-homologous in $M_a$, and \eqref{eq:two-slopes} can fail. For example, remove from $S^1\times S^2$ an open ball that meets the circle $S^1\times\{\mathrm{pt}\}$ in one trivial arc, and place one suture on the boundary sphere so that the two endpoints of this arc lie on different sides of it. Let $M$ be the resulting manifold, and let $a$ be the part of the circle in $M$. Then $M_a$ is a solid torus, and $\Gamma_n$ consists of two sutures, each of which meets a meridian disk of $M_a$ once. Hence $(M_a,\Gamma_n)$ is a product sutured manifold, and
\[
  h(M_a,\Gamma_n)=1\quad\text{for every }n,\qquad\text{although}\qquad h(M,\gamma)=\dim_{\mathbb{C}}\HFhat(S^1\times S^2;\mathbb{C})=2.
\]
Here we use the standard convention for signs on $S^1\times S^2$, in which the two bigons cancel \cite[Example~3.23]{AM25}.
\item \emph{Other slopes do not always determine zero surgery.} Let $K\subset S^3$ be a knot. Its $0$-surgery $S^3_0(K)$ has first Betti number $1$, so Theorem~\ref{thm:qhs3} applies to every slope except $0$. On the instanton side, Baldwin and Sivek \cite[Theorem~1.1]{BS24} proved that there are integers $r_0(K)$ and $\nu^\#(K)$ with
\[
  \dim_{\mathbb{C}}I^\#(S^3_{p/q}(K);\mathbb{C})=q\,r_0(K)+|p-q\,\nu^\#(K)|
\]
for all coprime integers $p\ne0$ and $q>0$. On $S^3_0(K)$ there are two versions of $I^\#$, one for the trivial bundle and one for the bundle whose first Chern class is dual to the meridian of $K$. If $\nu^\#(K)\ne0$, then the formula also holds for the slope $0$, for both versions. If $\nu^\#(K)=0$, it does not cover this slope. The two dimensions are then $r_0(K)$ and $r_0(K)+2$ in some order \cite[Theorem~1.13]{BS24}, and the surgeries with nonzero slope do not tell us in which order; see also \cite[Theorem~1.1 and Definition~1.3]{LY25}.
\end{enumerate}

\subsection*{Open problems}
The first problem asks for a finer form of Theorem~\ref{thm:main-sutured}. Let $(M,\gamma)$ be a balanced sutured three-manifold. Sutured Floer homology is a direct sum over the relative $\Spinc$ structures of $(M,\gamma)$, on which $H_1(M;\mathbb{Z})\cong H^2(M,\partial M;\mathbb{Z})$ acts freely and transitively. On the instanton side Li and Ye \cite[Theorem~1.1]{LY24} constructed a decomposition
\[
  \SHI(M,\gamma)=\bigoplus_{\kappa\in H_1(M;\mathbb{Z})}\SHI(M,\gamma,\kappa),
\]
which depends on choices and is defined up to a shift by an element of $H_1(M;\mathbb{Z})$.

\begin{conjecture}[Comparison in each $\Spinc$ structure]\label{conj:spinc}
Let $(M,\gamma)$ be a balanced sutured three-manifold with $H_2(M;\mathbb{Z})=0$. Then for every decomposition of $\SHI(M,\gamma)$ constructed in \cite[Theorem~1.1]{LY24} there is a relative $\Spinc$ structure $\mathfrak{s}_0$ such that
\[
  \dim_{\mathbb{C}}\SHI(M,\gamma,\kappa)=\dim_{\mathbb{C}}\SFH(M,\gamma,\mathfrak{s}_0+\kappa;\mathbb{C})
  \qquad\text{for all }\kappa\in H_1(M;\mathbb{Z}).
\]
\end{conjecture}

There are three reasons to expect this. The sums of both sides over all $\kappa$ agree by Theorem~\ref{thm:main-sutured}. The Euler characteristics of the summands agree up to one common sign, after a shift \cite[Theorem~1.1]{LY24}. The corresponding statement for sutured monopole homology is a theorem \cite[Theorem~1.3]{LY24}.

Theorem~\ref{thm:main-sutured} also gives a statement of this kind directly. Let $\mathcal{H}$ be a nice Heegaard diagram of $(M,\gamma)$, that is, one in which every region away from the boundary is a bigon or a square. The differential $\partial_I$ of \cite[Theorem~1.1]{Jia26} on the sutured Floer chain group $\SFC(\mathcal{H};\mathbb{C})$ preserves the relative $\Spinc$ structures, and its homology is isomorphic to $\SHI(M,\gamma)$. By the proof of \cite[Corollary~1.2]{Jia26},
\[
  \dim_{\mathbb{C}}H_*\bigl(\SFC(\mathcal{H},\mathfrak{s};\mathbb{C}),\partial_I\bigr)\;\le\;\dim_{\mathbb{C}}\SFH(M,\gamma,\mathfrak{s};\mathbb{C})
\]
for every relative $\Spinc$ structure $\mathfrak{s}$. The sums over all $\mathfrak{s}$ are equal by Theorem~\ref{thm:main-sutured}, so equality holds for every $\mathfrak{s}$. What remains open is whether the decomposition of $\SHI(M,\gamma)$ obtained in this way agrees with that of \cite{LY24}.

For a rational homology three-sphere $Y$, Conjecture~\ref{conj:spinc} would compare the two theories separately for each of the $|H_1(Y;\mathbb{Z})|$ $\Spinc$ structures.

\begin{question}[Cobordism maps]\label{q:natural}
Can the isomorphisms in Theorem~\ref{thm:qhs3} be chosen for all integral homology three-spheres so that they are compatible, up to sign, with the maps that homology cobordisms induce in the two theories?
\end{question}

Our proof compares dimensions and does not produce a map between the two vector spaces, so a positive answer needs a new idea.

\begin{question}[Zero surgery]\label{q:zero}
Let $K\subset S^3$ be a knot with $\nu^\#(K)=0$. Do $I^\#(S^3_0(K);\mathbb{C})$ and $\HFhat(S^3_0(K);\mathbb{C})$ have the same dimension?
\end{question}

This is a case of the conjecture of Kronheimer and Mrowka. The manifolds $S^3_0(K)$ are the simplest closed three-manifolds with infinite first homology, and Theorem~\ref{thm:qhs3} covers every other surgery on $K$. If $\nu^\#(K)\ne0$, then the surgery exact triangles determine both dimensions for the slope $0$ from those for the slopes $1$ and $-1$ \cite[\S6]{BS24}, \cite[Theorem~9.16]{OS04c}, so the answer is yes. If $\nu^\#(K)=0$, the triangles leave the two values $r_0(K)$ and $r_0(K)+2$ on each side. On the instanton side, Li and Ye ask whether the value is always $r_0(K)+2$ \cite[Question~1.13]{LY25}.

\begin{question}[Links]\label{q:links}
Let $L\subset S^3$ be a link with at least two components, and let $S^3(L)$ be its exterior with two meridional sutures on each boundary torus. Do $\SHI(S^3(L))$ and $\SFH(S^3(L);\mathbb{C})$ have the same dimension?
\end{question}

These groups are the instanton homology and the link Floer homology of $L$, so this is again a case of the conjecture. The second homology of the exterior is $\mathbb{Z}^{|L|-1}$. The differential of \cite{BLSY26} is constructed only when $H_2$ vanishes \cite[Remark~1.5]{BLSY26}, so even the inequality between the two dimensions does not follow from the results that we use.

\appendix

\section{Proof of Lemma~\ref{lem:handlebody-to-seifert}}\label{app:handles}

\begin{proof}[Proof of Lemma~\ref{lem:handlebody-to-seifert}]
Let $g_H \ge 0$ be the genus of the handlebody $H$. Embed $H$ as a standard (unknotted) genus-$g_H$ handlebody $H_1 \subset S^3$ so that its closed complement $H_2 := S^3 \setminus \interior(H_1)$ is also a compact connected oriented handlebody of genus $g_H$ with oriented boundary $\partial H_2 = -\partial H_1$. Equip $H_2$ with the reversed suture $-\gamma \subset \partial H_2$. Because both the boundary orientation and the suture orientation are reversed, the positive and negative boundary regions of $(H_2, -\gamma)$ are the same underlying subsurfaces with reversed orientations: $R_+(-\gamma) = -R_+(\gamma)$ (whose orientation agrees with $\partial H_2 = -\partial H_1$ and whose oriented boundary is $\partial(-R_+(\gamma)) = -\gamma$) and $R_-(-\gamma) = -R_-(\gamma)$. Since $(H_1, \gamma)$ is balanced and $\partial H_2$ is connected, we have $\chi(R_+(-\gamma)) = \chi(R_-(-\gamma))$ and $-\gamma \neq \emptyset$, so $(H_2, -\gamma)$ is a connected balanced sutured manifold.

By \cite[\S1]{EO08} (see also \cite[Theorem~1.1]{HKM09} and \cite[Theorem~2.22]{BS16b}), $(H_2, -\gamma)$ admits a cooriented contact structure $\xi_2$ with convex boundary whose dividing set is isotopic to $-\gamma$, and $(H_2, -\gamma, \xi_2)$ admits a compatible partial open book decomposition $(S, P, h)$ whose page $S$ is a compact connected oriented surface with $\partial S \neq \emptyset$.

We first arrange that $\partial S$ is connected without changing $(H_2, -\gamma)$. At any stage where $|\pi_0(\partial S)| = m > 1$, first choose a basis of pairwise disjoint properly embedded arcs in $P$ whose complement in $S$ deformation retracts onto $S \setminus P$, and replace $P$ by the union of thin disjoint rectangular neighborhoods of these basis arcs (restricting $h$ accordingly, which preserves the associated sutured manifold reconstructed from the same attaching curves \cite[(2)--(3)]{BS16b}); this leaves nonempty gaps of $\partial S \setminus P$ on every boundary component of $S$ (matching \cite[Definition~4.6]{JZ20}). Now choose a properly embedded arc $s \subset S$ whose two endpoints lie in $\partial S \setminus P$ on distinct components of $\partial S$, and form the positive stabilization $(S', P', h')$ of $(S, P, h)$ along $s$ in the sense of \cite[Definition~1.10]{EO08} (equivalently \cite[Definition~2.24]{BS16b}): $S'$ is obtained by attaching an oriented $2$-dimensional $1$-handle $B$ to $S$ along $\partial s$, $P' := P \cup B$, and $h' := D_\sigma \circ \widetilde{h}$, where $\widetilde{h}$ extends $h$ by the identity on $B$ and $D_\sigma$ is the right-handed Dehn twist along the closed curve $\sigma$ formed by $s$ and the core of $B$. Because $\partial s$ joins two distinct components of $\partial S$, attaching the oriented band $B$ preserves connectedness and orientability of the page while reducing $|\pi_0(\partial S)|$ by $1$. By \cite[Lemma~1.11]{EO08} (and \cite[(8)]{BS16b}), the balanced sutured manifold and compatible contact structure associated to $(S', P', h')$ remain isomorphic to $(H_2, -\gamma, \xi_2)$. Repeating this operation $m - 1$ times yields a partial open book decomposition $(S^*, P^*, h^*)$ of $(H_2, -\gamma, \xi_2)$ whose page $S^*$ is compact, connected, and oriented, with connected boundary $|\pi_0(\partial S^*)| = 1$ and nonempty $\partial S^* \setminus P^*$.

Now choose a basis of pairwise disjoint properly embedded arcs $c = \{c_1, \dots, c_r\}$ in $P^*$ with endpoints on $\partial P^* \cap \partial S^*$ such that $S^* \setminus \bigcup_{i=1}^r c_i$ deformation retracts onto $S^* \setminus P^*$ (thinning $P^*$ once more if needed). By \cite[\S\S4.1--4.2]{JZ20} (compare \cite[\S2.3]{BS16b}), the balanced sutured manifold $(H_2, -\gamma)$ is obtained from the product sutured handlebody
\[
U_1 := \bigl((S^* \times [-1,1]) / {\sim},\; \partial S^* \times \{0\}\bigr),
\]
where $(x, t) \sim (x, t')$ for all $x \in \partial S^*$ and $t, t' \in [-1,1]$, by attaching $r$ pairwise disjoint contact $2$-handles $h_1, \dots, h_r$ ($h_i \cong D^2 \times [-1,1]$) along the pairwise disjoint simple closed curves
\[
l_i := (c_i \times \{1\}) \cup (h^*(c_i) \times \{-1\}) \subset \partial U_1,
\]
each of which intersects the dividing set $\partial S^* \times \{0\}$ transversely in exactly two points. Explicitly, in the decomposition $H_2 = U_1 \cup h_1 \cup \dots \cup h_r$, each handle $h_i \cong D^2 \times [-1,1]$ meets $U_1$ along the attaching annulus $\partial D^2 \times [-1,1]$ (whose suture consists of two cocore arcs) and meets $\partial H_2 = -\partial H_1$ along the two disjoint free disks $D_i^\pm := D^2 \times \{\pm 1\}$, each intersecting the suture $-\gamma$ in a single properly embedded arc (see \cite[\S3.3, Fig.~3]{BS16b}).

Inside $S^3$, transfer the $r$ pairwise disjoint $3$-balls $h_1, \dots, h_r$ from $H_2$ into $H_1$, setting
\[
H_1' := H_1 \cup h_1 \cup \dots \cup h_r = S^3 \setminus \interior(U_1),
\]
with boundary suture $\gamma' := -\partial S^* \times \{0\} \subset \partial H_1' = -\partial U_1$. Viewed from $H_1$, each $h_i \cong D^2 \times [-1,1]$ is attached to $\partial H_1$ along the two disjoint disks $D_i^\pm \subset \partial H_1$, each intersecting $\gamma$ in a single properly embedded arc, while the remaining boundary annulus $\partial D^2 \times [-1,1]$ carries two longitudinal suture arcs connecting the endpoints of $\gamma \cap D_i^-$ to those of $\gamma \cap D_i^+$. After corner rounding, $(H_1', \gamma')$ is therefore obtained from $(H_1, \gamma)$ by attaching $r$ pairwise disjoint contact $1$-handles \cite[\S3.2, Fig.~2]{BS16b}. Conversely, $(H_1, \gamma)$ is obtained from $(H_1', \gamma')$ by performing sutured manifold decomposition along the $r$ pairwise disjoint product disks $D_i^{\mathrm{prod}} := D^2 \times \{0\} \subset h_i$, whose boundaries $\partial D_i^{\mathrm{prod}} = \partial D^2 \times \{0\}$ each intersect $\gamma'$ transversely in two points.

Set $\Sigma := -S^* \times \{0\} \subset S^3$ and $K := \partial \Sigma = -\partial S^* \times \{0\} \subset S^3$. Since $S^*$ is compact, connected, and oriented with connected boundary, $\Sigma$ is a Seifert surface for the knot $K \subset S^3$. Reversing both the orientation of $S^*$ and the interval coordinate $t \mapsto -t$ gives an orientation-preserving identification of $U_1$ with the thickened Seifert surface $(\Sigma \times [-1,1]) / {\sim}$, whose boundary orientation is opposite to that of $\partial H_1'$. Thus $(H_1', \gamma')$ is diffeomorphic as a balanced sutured manifold to $S^3(\Sigma) = (S^3 \setminus \interior(\Sigma \times [-1,1]),\, \partial \Sigma \times \{0\})$ (with $R_+(\gamma') = \Sigma \times \{-1\}$ and $R_-(\gamma') = \Sigma \times \{1\}$).

Finally, we verify \eqref{eq:handlebody-transfer-inv}. On the instanton side, reversing orientations commutes with contact $1$-handle attachment, so $(-H_1', -\gamma')$ is obtained from $(-H_1, -\gamma)$ by attaching $r$ contact $1$-handles; by \cite[\S3.2, Definition~3.2]{BS16b}, each contact $1$-handle attachment leaves the marked odd closure unchanged and therefore induces an isomorphism of complex vector spaces $\SHI(H_1, \gamma) \cong \SHI(H_1', \gamma')$. On the Heegaard Floer side, decomposing $(H_1', \gamma')$ along the $r$ product disks $D_1^{\mathrm{prod}}, \dots, D_r^{\mathrm{prod}}$ preserves sutured Floer homology over $\mathbb{Z}$ by \cite[Lemma~9.13]{Juh06} (whose cut arcs lie in regions meeting the surface boundary, hence carrying multiplicity zero in every disk domain, so the chain isomorphism holds with signs over $\mathbb{Z}$), giving $\SFH(H_1, \gamma; \mathbb{Z}) \cong \SFH(H_1', \gamma'; \mathbb{Z})$ and hence $\SFH(H_1, \gamma; \mathbb{C}) \cong \SFH(H_1', \gamma'; \mathbb{C})$ by the universal coefficient theorem. Since $(H_1', \gamma') \cong S^3(\Sigma)$, this proves \eqref{eq:handlebody-transfer-inv}.
\end{proof}

\section{Signs and Analysis for the Triangle Map}\label{app:triangle}

In this appendix we prove Propositions~\ref{prop:triangle-map} and~\ref{prop:diagonal}. We keep the notation of Section~\ref{sec:winding}. Subsection~\ref{subsec:homotopy} excludes bubbles. The three parts of Proposition~\ref{prop:triangle-map} are proved in Subsections~\ref{subsec:orientations}, \ref{subsec:chain-map}, and~\ref{subsec:returning-arc}. Proposition~\ref{prop:diagonal} is proved in Subsection~\ref{subsec:diagonal-count}, together with a count of bigons that we need in Subsection~\ref{subsec:chain-map}.

\subsection{Homotopy groups of the symmetric product}\label{subsec:homotopy}

The choice $d\ge 3$ controls the homotopy groups of the symmetric product $X:=\Sym^d(\interior(\Sigma))$. Since $\Sigma$ is compact and connected with nonempty boundary, $\interior(\Sigma)$ deformation retracts onto a finite wedge of circles, so $X$ has the homotopy type of the $d$-skeleton of a torus \cite[Lemmas~2--3]{KS06}; completing the $d$-skeleton adds cells of dimension at least $d+1\ge 4$, whence $\pi_2(X)=0$ (see \cite[Lemma~11.1]{Jia26}). For each attaching set $\mathbb{T}\in\{\mathbb{T}_{\boldsymbol\alpha},\mathbb{T}_{\boldsymbol\beta},\mathbb{T}_{\boldsymbol\eta}\}$, linear independence of its $d$ curves in $H_1(\Sigma;\mathbb{Z})$ implies that $\mathbb{T}\hookrightarrow X$ injects on $\pi_1$, and the homotopy long exact sequence of $(X,\mathbb{T})$ yields $\pi_2(X,\mathbb{T})=0$. Smoothing the product K\"ahler form near the big diagonal away from all three tori (as in \cite[Corollary~7.2]{Per08}, \cite[\S11.4, pp.~71--72]{Jia26}, and \cite[\S7.1]{AM25}) makes all three tori Lagrangian and weakly exact, so the area-index monotonicity condition on boundary disks is vacuous and neither sphere bubbles nor single-torus disk bubbles can occur.

\subsection{Agreement of orientation systems}\label{subsec:orientations}

Fix $n\ge 2$, a remaining copy, and its old summand. We equip the individual attaching circles with orientations and their Lie group Spin structures, and take the resulting product Spin structures on $\mathbb{T}_{\boldsymbol\alpha},\mathbb{T}_{\boldsymbol\beta},\mathbb{T}_{\boldsymbol\eta}$ together with their underlying Pin structures and induced coupled orientations on the pairs (following \cite[Convention~3.1, Example~3.27, and \S7.1]{AM25}; note that taking products of Spin structures avoids the Pin-product obstruction flagged in \cite[Example~3.27]{AM25}). Trivializing the extra rank-one orientation lines of \cite[\S7.1]{AM25} leaves the complexes unchanged up to isomorphism and preserves all complex homology dimensions.

We verify first that on the old pair $(\Sigma,\boldsymbol\alpha,\boldsymbol\beta)$ and on the new pair $(\Sigma,\boldsymbol\alpha,\boldsymbol\eta)$, this product-Spin complex computes the same complex homology dimensions $h(N,\delta)$ and $h(M_a,\Gamma_n)$ as the standard signed complexes of \cite{Juh06,Juh08,Jia26}. Indeed, on either pair, two Whitney strips with the same endpoints differ by a periodic domain and therefore have the same domain; concatenating one with the reverse of the other produces torus boundary loops whose homology classes give a relation among all attaching curves of that pair. Linear independence forces both winding vectors in $\pi_1(\mathbb{T})$ to vanish, so the boundary loops contract inside the respective tori, leaving a sphere in $X$ that is nullhomotopic since $\pi_2(X)=0$. Hence any two Whitney strips with the same endpoints are homotopic, so the ratio of any two coherent orientation systems is multiplicative on paths of generators and trivial on closed loops. Fix a base generator in each relative $\Spinc$ class, and for every other generator of the class one reference path from the base generator to it, that is, a homotopy class of Whitney strips. Such a class exists by \cite[Corollary~4.8 and Proposition~4.9]{Juh06}, whether or not it has a holomorphic representative. The signs along these reference paths realize this ratio by a diagonal matrix with entries $\pm1$ on the generators, giving a chain isomorphism over $\mathbb{Z}$ (compare \cite[Lemma~11.2]{Jia26}). We do not claim uniqueness of sign systems on the auxiliary pair $(\boldsymbol\beta,\boldsymbol\eta)$, which carries thin periods; there we use the chosen product-Spin orientations explicitly.

\subsection{The triangle product is a chain map}\label{subsec:chain-map}

Use the triangle product with the auxiliary element $\Theta\in\mathbb{T}_{\boldsymbol\beta}\cap\mathbb{T}_{\boldsymbol\eta}$, ordering $\boldsymbol\beta$ and $\boldsymbol\eta$ so that the small winding triangles in Subsection~\ref{subsec:triangularity} represent positively oriented domains (matching \cite[Convention~3.1]{AM25}). Restricting at the source and projecting at the target to the fixed copy and its old summand defines a linear map in one of the two directions between them (restriction and projection commute with the pair differentials because those preserve relative $\Spinc$ classes).

For each fixed $n\ge 2$, fix a split surface complex structure $j$ on $\Sigma$ compatible with the strip and radial charts of Section~\ref{sec:winding}, and choose simultaneously generic nearly symmetric strip paths and triangle perturbation data arbitrarily close to the split structure, agreeing on the cylindrical ends and remaining split near the big diagonal and near the divisors of configurations containing a chosen interior test point of any region of the triple or a point of a collar of $\partial\Sigma$, with these neighborhoods disjoint from the three attaching tori (compare \cite[Definition~3.1, Theorem~3.4, and \S8.2]{OS04a}, \cite[\S5]{Juh16}, and \cite[\S11.4]{Jia26}). Positivity of intersections keeps all domains nonnegative, collar avoidance keeps all curves in a fixed compact subset of $X$, and admissibility gives finitely many nonnegative domains at fixed ends \cite[Proposition~5.12 and Definition~5.13]{Juh16}. For any fixed endpoints, equal domains determine equal boundary windings on each attaching torus and hence a unique homotopy class (since $\pi_2(X)=0$ and each torus injects on $\pi_1$), fixing symplectic area per domain and giving uniform energy bounds as the perturbations tend to the split limit. Because $\pi_2(X)=\pi_2(X,\mathbb{T})=0$, no sphere bubbles or single-torus disk bubbles arise in the Gromov compactification, leaving only the three strip breakings; by \cite[\S3.6, (32)--(33)]{AM25}, the triangle product is therefore a signed chain map once $\partial\Theta=0$.

The auxiliary element $\Theta$ uses the sole intersection of $\mu$ and $\lambda_n$ together with one intersection of each Hamiltonian pair $(\beta'_j,\eta'_j)$, chosen in Subsection~\ref{subsec:triangularity} by the cyclic side order of its triangles. Every auxiliary generator uses the unique point of $\mu\cap\lambda_n$, since these curves miss all translated pairs. The boundary of an auxiliary strip on either winding circle is therefore an integral number of full turns. Subtracting one signed elementary lobe domain at each differing translate corner leaves a periodic domain, so homological independence forces both full-turn coefficients to vanish and leaves only thin periods. Consequently, every nonnegative auxiliary domain is confined to the disjoint translated annuli apart from its constant winding coordinate. In Maslov index one, a nonnegative sum of lobe domains must be a single elementary lobe in one translated annulus. For sufficiently close generic data (as justified by the split-limit continuation argument in Subsection~\ref{subsec:diagonal-count}), each such single-lobe domain contributes a unique regular strip with its split determinant orientation. By \cite[Example~3.27]{AM25} (applied to the product Spin structures), the two bigons in the single moving coordinate carry a common tensor sign from the constant factors, while \cite[Example~3.23]{AM25} gives opposite signs in the moving coordinate. Hence the two bigons cancel over $\mathbb{Z}$, proving $\partial\Theta=0$ and establishing that the triangle product with $\Theta$ is a chain map over $\mathbb{Z}$.

\subsection{The returning arc}\label{subsec:returning-arc}

For any triangle between the prescribed summands, the coefficient of its boundary on the returning arc of $\lambda_n$ outside $A$ is zero. For a matching generator and its lift this holds for the small triangle. For any other endpoints in the two summands, join them to a matching pair by domains on the old and new diagrams, which exist by the difference criterion \cite[Corollary~4.8 and Proposition~4.9]{Juh06}. On the new side the difference vanishes already in $F$ using the helix segment in $A$, so adjusting by full $\boldsymbol\alpha$ and $\boldsymbol\eta'$ turns (without adding any full $\lambda_n$ turn) yields a connecting domain with zero returning coefficient. Any remaining difference from the glued matching triangle is triply periodic and hence has zero returning coefficient. The same reasoning for pair strips and auxiliary strips shows that this condition also persists under breaking, so the product counts the entire projected chain map.

\subsection{The diagonal entries}\label{subsec:diagonal-count}

We now pass from the split limit to generic nearby data at fixed $n\ge 2$, ruling out broken limits even with changed intermediate corners. Let $u_\nu$ be a sequence of holomorphic triangles in the fixed domain $D_{\mathrm{diag}}$ (or auxiliary bigons in a fixed single-lobe domain) for perturbations converging to the split structure $j$. By the uniform energy bound established above, Gromov compactness, in the setting of \cite[Definition~3.1 and Lemma~3.5]{OS04a}, yields a broken limit building whose component domains are nonnegative and sum to the relevant prescribed total domain ($D_{\mathrm{diag}}$ or the single lobe). On the split symmetric product $\Sym^d(\Sigma,j)$, if any moving coordinate of a component entered an open region outside the support of its domain, the open mapping theorem (passing to a local branched parameter if needed) would force strictly positive local multiplicity there. Hence every moving coordinate is confined to the closed support of the relevant total domain throughout the entire broken building. Because the disjoint annuli each contain exactly one point at the external vertices, continuity forces each annulus to retain exactly one point in every level of the building, with no collisions or permutations between annuli; thus every level splits into independent one-coordinate problems.

We check that no nonconstant strip level can occur in a broken diagonal limit, regardless of any changed intermediate corners:
\begin{itemize}
\item In a translated annulus, the total diagonal domain $D_{\mathrm{diag}}$ covers only a proper part of one lobe. Any nonconstant $(\beta'_j,\eta'_j)$-strip domain differs from a sum of lobes by thin periods and must cover at least one full lobe, so no auxiliary strip fits inside $D_{\mathrm{diag}}$. Moreover, a radial $\alpha$-strand meets each of $\beta'_j$ and $\eta'_j$ in a single point, so it supports no nonconstant strip with either circle.
\item In $A$, the horizontal core $\mu$ and the helix $\lambda_n$ meet in a single point, ruling out nonconstant $(\mu,\lambda_n)$-strips. Any $(\alpha,\lambda_n)$- or $(\alpha,\mu)$-strip confined to the closed support of $D_{\mathrm{diag}}$ lifts to the universal covering strip of $A$, where the fixed lifted radial line meets the fixed lifted helical (or horizontal) line in at most one point; hence any such strip has both endpoints at that same intersection and zero symplectic area by exactness of the contractible lines upstairs.
\end{itemize}
Similarly, an elementary auxiliary bigon has total domain equal to a single lobe and admits no decomposition into two nonconstant strips. Therefore every limiting configuration is unbroken: it is the unique split holomorphic representative in its domain (up to $\mathbb{R}$-translation for a bigon).

Finally, in each coordinate the three-cornered split disk is unique by uniformization and regular of index zero. In the covering strip of $A$, the boundary winds once around interior points of the lifted triangle and zero times outside, so positivity gives degree one before uniformization even when the projection winds several times. Straightening the sides near the three corners (each of interior angle $a\pi$ with $0<a<1$), a decaying holomorphic variation behaves at worst like $z^a$ near a corner; dividing by the derivative of the uniformizing map (of order $z^{a-1}$) produces a holomorphic tangent vector field on the disk tangent to its boundary and vanishing at the three marked points. Doubling gives a holomorphic section of the tangent bundle of the sphere twisted down by three points, $\mathcal{O}(2-3)=\mathcal{O}(-1)$, which has $H^0=H^1=0$ (equivalently, the kernel vanishes and the real index is $2+1-3=0$, so the cokernel also vanishes). Likewise, for an elementary two-cornered auxiliary bigon, doubling with two marked points gives $\mathcal{O}(2-2)=\mathcal{O}(0)$, whose one-dimensional real kernel is generated by $\mathbb{R}$-translation and whose cokernel vanishes. The constant coordinates contribute neither kernel nor cokernel, since the curves meet transversely. Covering projection does not alter the linearized boundary problem, and other radial intersections along the sides of the long lifted triangle impose no marked points. By the implicit function theorem and compactness, for a single sufficiently close generic perturbation at fixed $n$ covering the finitely many diagonal and auxiliary counts simultaneously, each diagonal triangle continues uniquely with orientation sign $\pm 1$ over $\mathbb{Z}$, and the split auxiliary bigon counts persist with their opposite signs.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}